\documentclass[a4paper,11pt,onecolumn]{quantumarticle}
\pdfoutput=1
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{hyperref}
\definecolor{deep}{HTML}{194661}
\definecolor{teal}{HTML}{05746F}
\definecolor{clay}{HTML}{AD4D23}
\hypersetup{colorlinks=true,linkcolor=deep,citecolor=teal,urlcolor=deep}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\TT}{|T\rangle}
\newcommand{\raw}{N_{\mathrm{raw}}}
\newcommand{\Tr}{\operatorname{Tr}}
\begin{document}
\title{Time and Raw-State Consumption for Magic-State Distillation on a Two-Dimensional Grid}
\author{Tianhang Lu}
\author{Runtian Ren}
\author{Shengcai Liu}
\email{liusc3@sustech.edu.cn}
\author{Ke Tang}
\email{tangk3@sustech.edu.cn}
\affiliation{Guangdong Provincial Key Laboratory of Brain-Inspired Intelligent Computation, Department of Computer Science and Engineering, Southern University of Science and Technology, Shenzhen 518055, China}
\date{3 January 2027}
\maketitle
\begin{abstract}
How many noisy magic states must a factory consume to deliver $k$ accurate $T$ states at prescribed sites by a common deadline? We study a two-dimensional grid with constant quantum storage per tile, a reliable local classical array, finite signal speed and at most $F$ raw trials per tick. Each success has an independent hidden phase error of fixed positive probability below the stabilizer threshold. For joint infidelity at most $\epsilon\in(0,1/100]$, write $L=\ln(k/\epsilon)\le k$. We prove that the expected number $\raw$ of successful inputs and the deadline $T$ satisfy $\raw T^2=\Omega(kL)$. With a linear input budget the optimal time is $\Theta(k/F+\sqrt L)$. A row and column construction attains this bound with local classical decoding. For every $1\le x\le L$, a schedule that retains quantum registers between batches uses $O(kx)$ trials and takes $O(kx/F+\sqrt{L(1+\ln x)/x})$ ticks. Together the bounds determine the optimal time exponent when the budget per output and the load scale as powers of $L$. Matching them up to constants for all budgets is equivalent to preparing one state on a square of side $s$ in $O(s)$ ticks with infidelity $\exp(-\Omega(s^3))$. We prove a sharp logarithmic loss for our recursive circuit. The general single-output question remains unresolved.
\end{abstract}

\section{Introduction}
A layer of $k$ gates waits for its last magic state. Pooling noisy inputs can improve accuracy, but a distant trial cannot help a site before a signal arrives. How many inputs must be consumed to meet a common deadline with high joint fidelity?

Suppose each of $k$ prescribed sites on a square grid can start a trial at every tick. Every trial succeeds, but its state has an independent hidden phase flip of fixed positive probability below the stabilizer threshold. For fixed joint error tolerance and a linear trial budget, the optimal wait is $\Theta(\sqrt{\ln k})$ ticks. With order $k(\ln k)^{1/3}$ trials the optimal time falls to $(\ln k)^{1/3+o(1)}$. How much of this speedup survives when sources can fail and only a fraction can run simultaneously?

\subsection{Our Contributions}
Write $F$ for the maximum number of simultaneous trials, $A=k/F$ for the load, and $L=\ln(k/\epsilon)$ for the accuracy parameter at joint infidelity $\epsilon$. We assume $L\le k$, independent heralded trials with fixed success probability, and hidden phase error $0<e<(1-1/\sqrt2)/2$ on success. A tile holds a constant number of quantum registers. Signals travel at bounded speed and the initial state is a product of stabilizers. The upper bounds include a local classical array whose size and bandwidth are specified in Section~\ref{sec:model}. A budget factor $D\ge1$ permits order $kD$ raw inputs. Table~\ref{tab:bounds} gives lower and upper bounds on deterministic deadlines, suppressing constant factors. The converse charges the actual mean number of successes. The constructions respect a worst-case trial budget, including failed attempts.

\begin{table}[htbp]
\centering
\caption{Bounds on logical time for fixed source parameters. The table uses $P(x)=1+\ln x$ and $R=\min\{D,\max\{1,(L/A^2)^{1/3}\}\}$. Rows can overlap.}\label{tab:bounds}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Regime & Necessary scale & Sufficient scale\\
\midrule
Linear budget & $A+\sqrt L$ & $A+\sqrt L$\\
$A\ge\sqrt L$, any budget & $A$ & $A$\\
General & $H_D=\max\{A,(AL)^{1/3},\sqrt{L/D}\}$ & $H_D\sqrt{P(R)}$\\
$F=k$, $D\ge (LP(L))^{1/3}$ & $L^{1/3}$ & $(LP(L))^{1/3}$\\
\bottomrule
\end{tabular}
\end{table}

Let $\raw$ denote the expected number of successful inputs. Theorem~\ref{th:cost} proves $\raw T^2=\Omega_e(kL)$, even for controllers that reassign trials in response to earlier flags. At linear consumption this gives the lower bound in the first row of Table~\ref{tab:bounds}. Theorem~\ref{th:cross} attains it with $O_e(k)$ trials on every execution. When $A\ge\sqrt L$, the trial cap already determines the optimal order of the deadline.

For a larger budget, Theorem~\ref{th:retained} allows any choice $1\le x\le\min\{D,L\}$ and achieves
\[
 O_e(kx)\ \text{trials},\qquad
 T=O_e\big(Ax+\sqrt{L(1+\ln x)/x}\big).
\]
The first term charges the time to supply the inputs. The second charges the final distillation and delivery. Taking $x=R$ as defined in the table gives the general upper bound there. In particular, if $A=L^{f+o(1)}$ and $D=L^{g+o(1)}$ for fixed $f,g\ge0$, the optimal time is
\[
 L^{\max\{f,(1+f)/3,(1-g)/2\}+o(1)}
 \qquad\text{(Corollary~\ref{cor:powers}).}
\]
With $F=k$ the exponent reaches $1/3$ at $D=L^{1/3}$. At this budget the lower bound is $\Omega_e(L^{1/3})$ and the construction takes $O_e(L^{1/3}\sqrt{1+\ln L})$ ticks. The last row of the table allows a larger budget.

The remaining gap has an equivalent local formulation (Theorem~\ref{th:onebox}). Matching the lower bound up to constants for every budget is equivalent to producing one state in $O_e(s)$ ticks on a square of side $s$ with infidelity $\exp(-\Omega_e(s^3))$. For our recursive circuit the best error exponent is $\Theta_e(s^3/(1+\ln s))$ under the conventions of Theorem~\ref{th:sharp}. The restrictions on this converse matter. A grid has room for order $s^2$ live qubits, and a general protocol can use them without exposing the intermediate registers of our circuit.

\subsection{Our Techniques}
In the opening example, sites separated by more than twice the propagation radius have disjoint past cones. After fixing shared randomness these cones are independent. On each measurement record, replacing every successful input by a stabilizer mixture gives a lower bound on the local failure probability in terms of the number actually consumed there. Averaging over records before combining the independent tests yields a bound on mean consumption (Section~\ref{sec:lower}).

To meet this bound, the line circuit in Section~\ref{sec:line} first produces many outputs along each row. A single bad row can corrupt all its outputs. Each column takes just one bundle from each row computation. Controlling the number of bad rows therefore protects every column simultaneously (Section~\ref{sec:cross}).

With a larger input budget the grid must process successive arrivals while earlier quantum states still occupy space. Section~\ref{sub:confidence} couples a classical confidence to each returned quantum register. An exponential moment controls the error of the whole register, including correlations between its wires. A schedule with two alternating storage banks accounts for both the first delivery and the interval between deliveries.

Section~\ref{sub:onebox} isolates the one-output problem. Sections~\ref{sec:obstruction}--\ref{sec:sharing} then examine what information an intermediate operation preserves. Invisible sign changes explain the loss in the recursive circuit. A separate stabilizer argument constrains processors with small quantum memory. Finally, we show why splitting the inputs of a single parent among many suppliers still leaves an obstruction under fixed wiring.

\subsection{Relation to Earlier Work}

\paragraph{Input cost and workspace.}
Magic-state distillation uses stabilizer processing to purify a noisy non-Clifford resource~\cite{bk,reich}. Haah et al.~\cite{haah} stagger input injections to control space per output. Theorem~1.1 of Wills, Hsieh and Yamasaki~\cite{wills} gives a bounded input-to-output ratio for controlled-controlled-$Z$ (aka CCZ) states at arbitrarily small target error under local stochastic noise below a threshold. Good codes with transversal non-Clifford gates~\cite{gg} and the binary extension field constructions of Gong et al.~\cite{gong} provide related ways to implement cubic phases. In our setting the input and output are both single-qubit $T$ states. Section~\ref{sec:line} gives a line circuit with a bound on the failure probability of the entire batch, including conversion, input shortages and decoding. Constant input overhead alone leaves open how long a specified set of sites must wait.

\paragraph{Location and time.}
Jones~\cite{jones} and O'Gorman and Campbell~\cite{og} separate correlated outputs between levels. Ding et al.~\cite{ding} map and schedule multilevel factories, and Hirano and Fujii~\cite{hirano} study local preparation to reduce transport. Dynamic pipelines, random completion and recursive layouts also arise in architecture studies~\cite{wang,price,recursive}. Here the relevant event is that every marked site has its state at the same deterministic tick. Section~\ref{sec:cross} uses separation to control that event, while Section~\ref{sec:lower} limits any local scheduler by counting successful inputs inside disjoint causal regions. Nguyen and Pattison~\cite{np} study the overhead of simulating a quantum circuit with fast classical processing. Our timing proof charges transport and decoding on a specified local classical array.

\paragraph{Information passed between batches.}
The erasure thresholds in Section~\ref{sub:confidence} implement generalized minimum distance decoding~\cite{forney}. Soft information also guides fault-tolerant postselection~\cite{bombin}. Our decoder passes a confidence value and a quantum register to the next call even on a doubtful return. A bound on their joint state allows all runs to count towards the delivery guarantee.

\paragraph{Lower bounds.}
Stabilizer nullity~\cite{nullity} bounds the number of outputs obtainable from pure resources. For full-rank mixed inputs, purification bounds already limit the accuracy of a postselected output~\cite{fang,reg}. In particular Theorem~4 of Regula~\cite{reg} gives a stronger single-record comparison than we need. The additional step here is to aggregate such comparisons over records of random lengths and over sites while charging mean consumption. Bounds on suppression order at fixed circuit size~\cite{order,cubic} concern a different limit. We fix the positive input error and let the grid and circuit grow.

The memory argument in Section~\ref{sec:limits} uses the Schmidt rank bound for sequential preparation~\cite{seq} and is related to stabilizer trellises~\cite{trellis} and connectivity constraints on codes~\cite{sep}. It converts a restriction on live quantum memory into a bound on the fidelity of an accepted output, allowing the processor to keep its entire classical record.

\section{Delivery Model}\label{sec:model}
\paragraph{Two levels of the model.}
A tick is a unit of logical time. We first count ticks and raw trials with ideal stabilizer processing. The supplies still have hidden errors. We then account for noisy logical locations and translate ticks to physical cycles at a common distance $d$. The upper bounds use the classical resources specified below in both analyses.

\paragraph{States and operations.}
Write $X,Y,Z$ for the Pauli matrices and let
\[
 \TT=(|0\rangle+\exp(i\pi/4)|1\rangle)/\sqrt2,\quad
 \Pi_T=\TT\langle T|,\quad \rho_e=(1-e)\Pi_T+eZ\Pi_T Z,
\]
\[
 a=\tfrac12(1+1/\sqrt2),\quad b=1-a .
\]
The eigenbasis of $(X+Y)/\sqrt2$ is called the magic basis. Its negative vector is $Z\TT$. Applying this Clifford or the identity with equal probability and forgetting the coin dephases in that basis. For a register we use one independent coin per wire. This preserves joint overlap with the target and need not make its signs independent. The best stabilizer overlap with $\Pi_T$ is $a$, by maximizing the Bloch inner product over the six Pauli poles. The state $\rho_b$ is an equal mixture of the positive $X$ and $Y$ poles. We fix $0<e<b$ and allow product stabilizer initialization, Clifford gates, Pauli measurements, classical randomness, feedforward and discards. Raw trials are the only source of magic. We call all the listed stabilizer operations free when counting magic inputs. They still take space and time on the grid.

\paragraph{Locality and load.}
Fix $k$ distinct marked output tiles in advance on a square mesh of $W^2=\Theta(k)$ equipped tiles. Each tile can hold a fixed number of logical registers, including work and transport registers, and can initiate one trial per tick. One tick allows a constant number of layers of bounded-arity operations within each tile and between neighbors. In particular, an extended Pauli measurement must be implemented with these local operations. Messages and gates have bounded speed. Local classical control can exchange neighbor words of $O(\log(2k))$ bits and add and compare such words in a tick. The initial registers are product stabilizers. Local measurements and classical controls may be adaptive. After fixing any shared classical randomness, disjoint past cones use independent primitive randomness. Shared seeds are independent of subsequent inputs. Their fixation leaves a local protocol with no instantaneous global allocator. No long-range entanglement or magic stock is provided initially.

At most $F$ attempts may start in a tick on any execution, $1\le F\le k$. The cap constrains which local policies are feasible. No instantaneous message indicates how many slots other tiles use. Each trial takes one tick, independently succeeds with fixed probability $0<p\le1$ and returns a fresh $\rho_{e}$ on success. Failure is flagged and supplies only a stabilizer state. A successful input is a product with the prior system. Neither the controller nor the fault process receives side information about its phase label.

\paragraph{Physical clock and faults.}
Each logical location, including storage, has a local Pauli fault with probability at most $C\exp(-c d)$. Faults may depend on past visible records subject to the same locality and randomness assumptions. The final output channel includes an independent $Z$ on each marked output with probability
\[
 c_1\exp(-C_1 d)\le q_d\le C_2\exp(-c_2 d),\qquad q_d\le1/2 .
\]
The constants are positive. No record reveals this last fault. These channels act on logical qubits, with the required frame applied. Each equipped tile including source and workspace costs $\Theta(d^2)$ physical qubits, and each logical tick costs $\Theta(d)$ physical cycles at a common integer distance $d$. All outputs coexist at the deadline. The instructions and trial calendar may be precomputed. Tile capacities are independent of $k,F,\epsilon$, but may depend on the fixed source parameters. We seek schedules for all allowed placements with sufficiently large fixed capacities. 

\paragraph{Control.}
The upper bounds use an additional reliable square of $O(d^2)$ constant-bit classical cells per tile with nearest-neighbor links operating every physical cycle, including across tile boundaries. Traversing a tile takes order $d$ cycles. Links can carry a serial stream during a tick. We include storage for preloaded code tables. The cone bounds allow arbitrary local classical computation. The constructive time estimates include syndrome transport and decoding. In particular a link of the cell array can transmit $\Theta(d)$ bits during a tick without transmitting a signal across more than a constant number of tiles. Constants in asymptotic bounds can depend on $p,e$ and the fixed hardware parameters.

\paragraph{Accuracy and distance.}
At the deterministic deadline $T$ the unconditional state $\sigma$, including failed runs, must satisfy
\[
 \Tr(\Pi_T^{\otimes k}\sigma)\ge1-\epsilon,\quad
 0<\epsilon\le 1/100,\quad L=\ln(k/\epsilon)\le k .
\]
The lower floor on terminal error is a separate hypothesis used to force a distance cost. The adjoint final channel sends $\Pi_T$ to an operator of norm $1-q_d$. Thus $1-\epsilon\le(1-q_d)^k$ forces $d=\Omega(L)$. Conversely a schedule of polynomial length with ideal error at most $\epsilon/3$ works at $d=\ceil{C_3 L}$ for large enough $C_3$. Couple to ideal processing up to the first fault and sum probabilities over $O(W^2(T+1))$ locations including idles. The probability of any fault is then bounded by $C^\prime W^2(T+1)\exp(-c^\prime d)$, at most $2\epsilon/3$ since the schedules have polynomial length in $k$. This gives $\Theta(kL^2)$ qubits and $\Theta(LT)$ cycles at this distance.

\paragraph{Budgets and targets.}
Let $\raw$ denote the expected count of successes, including unused supplies. The expected trial count is $\raw/p$ by conditioning immediately before each trial. Our constructions bound trials on every run. Write $A=k/F$, let $D\ge1$ denote an allowed input factor per output, and put $P(x)=1+\ln x$ for $x\ge1$. We compare budgets up to constant factors. An upper bound at factor $D$ uses at most $C_{\mathrm{up}}kD$ trials on each execution. A lower bound assumes only $\raw\le C_{\mathrm{lo}}kD$ and its constant may depend on $C_{\mathrm{lo}}$. Both constants are independent of $k,F,D,\epsilon$. These conventions do not assert feasibility for exactly $k$ trials at $D=1$. For a target on a disjoint adjacent pair of the form $U(\TT\otimes|0\rangle)$ with fixed two-qubit Clifford $U$, apply $U$ on delivery, or invert and discard the auxiliary qubit for a converse. This costs constant time and preserves the bounds when terminal noise is expressed in the decoded frame.

\section{A Lower Bound from Disjoint Past Cones}\label{sec:lower}
A large mean number of successful inputs somewhere on the grid says little about the information available at a marked tile. We compare the two source states on each local measurement record before averaging over its length.

\begin{theorem}[Consumption and time]\label{th:cost}
In the model of Section~\ref{sec:model}, for fixed $0<e<b$ and $0<p\le1$, unconditional joint fidelity at least $1-\epsilon$ requires
\[
 N_{\rm raw}=\Omega_e\left(k+L+\frac{kL}{T^2}\right).
\]
In particular $N_{\rm raw}T^2=\Omega_e(kL)$. If $N_{\rm raw}\le Ck$ for a fixed $C$, then $T=\Omega_{e,C}(k/F+\sqrt L)$.
\end{theorem}

\begin{proof}
We use two comparisons. The first charges at least one success per target up to a fixed factor. The second forces repeated expenditure in regions that cannot communicate by the deadline.

\emph{Charging the output count.}
First grant each supplied input as a pure $\TT$ followed by a random phase flip. Refine all randomness and measure discarded qubits in Pauli bases. On a pure branch the number of qubits minus the binary rank of its Pauli stabilizers increases by at most one per input. Adding stabilizer ancillas and Clifford gates preserve this difference. A Pauli measurement can lose at most one anticommuting generator and replaces it by the measured observable. Removing a measured product qubit removes just one independent stabilizer. Thus with fewer than $k$ successes a nonidentity Pauli stabilizes the final $k$ qubits up to sign. Either eigenspace has target weight at most $a$ since the absolute Pauli expectation is at most $1/\sqrt2$. If $N$ is the random success count, then $\epsilon\ge b\Pr(N<k)$ and $\raw=\mathbb E[N]\ge k\Pr(N\ge k)\ge k(1-\epsilon/b)$. This is the stabilizer nullity argument of Beverland et al.~\cite{nullity}, applied separately on each refined branch.

\emph{Selecting independent tests.}
The count bound excludes a zero deadline. Fix the initial shared randomness so that conditional infidelity is at most $2\epsilon$ and conditional mean consumption at most $4N_{\rm raw}$. The two violating sets have total probability at most $3/4$ by Markov's inequality.

Choose $g\ge c_0\max\{1,k/T^2\}$ marks with disjoint backward cones. Indeed each greedy choice eliminates at most $O(T^2)$ marks within twice the propagation radius. Use the full cones allowed by signal speed, independently of measurement results. A cone includes all classical controls capable of reaching the mark. Trace out outgoing systems and sum over outside histories. Causality leaves a local preparation from product stabilizers, independent raw successes and free operations. In particular no outcome observed only outside the cone is a condition on this preparation.

Let $n_i$ count successes in cone $i$ and $u_i=\mathbb E[n_i]$ under the fixed seed. Then $\sum_i u_i\le4N_{\rm raw}$. 

\emph{Comparing one record.}
Return to the mixed supplies, without revealing their signs. Fix a positive-probability local record $z$ with $n$ successes. The branch map is the same completely positive map for the two input choices $\rho_e^{\otimes n}$ and $\rho_b^{\otimes n}$. It includes flag probabilities, causal Pauli faults and the stopping decisions on that record. For the latter input the normalized output fidelity is at most $a$. Since $(e/b)\rho_b\preceq\rho_e\preceq((1-e)/a)\rho_b$, tensoring and applying the branch map bounds failure mass from below and record probability from above. In detail, let $\sigma_z(q)$ denote the unnormalized single-qubit output on this record for input error $q$. Then
\[
 \frac{\Tr[(I-\Pi_T)\sigma_z(e)]}{\Tr[\sigma_z(e)]}
 \ge \frac{(e/b)^n}{((1-e)/a)^n}
       \frac{\Tr[(I-\Pi_T)\sigma_z(b)]}{\Tr[\sigma_z(b)]}.
\]
Both input states are full rank, so the denominator on the right is positive. This gives conditional infidelity at least
\[
                 b r^n,\qquad r=\frac{ae}{b(1-e)}\in(0,1).
\]
This includes $n=0$. To compare with Theorem~4 of Regula~\cite{reg}, the same two operator inequalities with the free state $\rho_b^{\otimes n}$ bound the projective robustness by $r^{-n}$. With free overlap $a$, that theorem gives $b/(b+a r^{-n})\ge b r^n$ on a postselected record. The simpler exponential suffices here.

Averaging over actual local records and applying convexity gives marginal infidelity $\delta_i\ge b\,\mathbb E[r^{n_i}]\ge b r^{u_i}$.

\emph{Combining the tests.}
The selected tests have a product law under the fixed seed. Their joint pass probability dominates the full target fidelity. Hence
\[
  1-2\epsilon\le \prod_{i=1}^g(1-\delta_i)
  \le \exp\left(-b\sum_i r^{u_i}\right)
  \le \exp\left(-bg r^{4N_{\rm raw}/g}\right).
\]
Since $-\ln(1-2\epsilon)\le3\epsilon$,
\[
 4N_{\rm raw}\ln(1/r)\ge g\ln\frac{bg}{3\epsilon}
                  =\Omega\big(g\ln(g/\epsilon)\big)
\]
for $g\ge1$ and $\epsilon\le1/100$. Since $gL=g\ln(g/\epsilon)+g\ln(k/g)$ and $g\ln(k/g)\le k$, the output count bound absorbs the second term. Thus $\raw=\Omega_e(gL)$, and $g=\Omega(\max\{1,k/T^2\})$ gives the stated bound. Use $N_{\rm raw}\le FT$ for the load term and $N_{\rm raw}\le Ck$ for the square root.
\end{proof}

For example, $T=O(L^{1/3})$ would require $\Omega_e(kL^{1/3})$ successes. At $F=k$ this is already the order of all available trial slots. The proof uses $e>0$ precisely in the record comparison. A perfect heralded state has no positive free component that survives every record.

If $\raw=O(kD)$, use both this inequality and $\raw\le FT$ in Theorem~\ref{th:cost}. The lower scale is
\begin{equation}\label{eq:streamLB}
 T=\Omega_e(H_D),\qquad
 H_D=\max\{A,(AL)^{1/3},\sqrt{L/D}\}.
\end{equation}
The second term charges the time needed to supply the inputs used within a region of area $O(T^2)$.

\section{A Distillation Circuit on a Line}\label{sec:line}
\begin{lemma}[Batch primitive]\label{th:raw}
For fixed $0<e<b$, $r\ge1$ and $0<\eta\le 1/100$, under ideal processing one can prepare $r$ outputs with joint infidelity at most $\eta$ using $O_e(r+\ln(1/\eta))$ trials and logical qubits. For $d=\Omega(r+\ln(1/\eta))$ a path with $\Theta(r+\ln(1/\eta))$ tiles suffices in $O_e(r+\ln(1/\eta))$ ticks before imposing the global trial cap.
\end{lemma}

Constant-overhead distillation and good codes supporting transversal non-Clifford gates are established tools~\cite{wills,gg}. We give the construction needed here to track batch failure, workspace, the dependence on $e$ and the cost of preparing the final single-qubit resources. The last conversion measures relative signs and requires no perfect catalyst.

\begin{proof}[Construction for Lemma~\ref{th:raw}]
Use the Garcia--Stichtenoth tower over $\mathbb F_{256}$ with parameter $16$~\cite[Sec.~5]{grz}. At integer level $h\ge1$ it supplies at least $15\cdot16^h+1$ rational places and genus $g\le16^h$. Set
\[
 N=225\cdot16^{h-1},\quad l=N/15,\quad K=\floor{0.33N},\quad t=\floor{0.02N}.
\]
Choose $N$ physical symbol positions $P_j$, $l$ message positions $Q_i$, and a further point $\infty$. These are all distinct since $N+l=15\cdot16^h$ and the pole is separate. In particular $g\le16N/225$. Put $Q=\sum_i Q_i$. Write $\mathcal L(B)$ for the space of functions with divisor at least $-B$, including zero. We use Riemann--Roch~\cite[Theorem~2.2]{wills}. Evaluation at additional points off the support is onto when subtracting them leaves degree at least $2g-1$, by taking the dimension difference. Here
\[
 3K<N,\qquad K-2t-l-3g\ge0.01N-1 .
\]

\emph{Encoding and gates.}
Encode message $u$ as the uniform superposition of evaluations at the $P_j$ of $f\in \mathcal L(K\infty)$ satisfying $f(Q_i)=u_i$. Message evaluation is onto, and physical evaluation is injective by degree. In a binary field basis this is a Clifford isometry by linear extension and uniform superposition over the kernel. Use three such blocks. On $\mathcal L(3K\infty)$, physical evaluation is still injective, so there are field coefficients $\lambda_j$ with
\[
 \sum_j\lambda_j f(P_j)=\beta\sum_i f(Q_i)
 \quad\text{for all } f\in \mathcal L(3K\infty),
\]
where the absolute field trace $\operatorname{tr}:\mathbb F_{256}\to\mathbb F_2$ of $\beta$ is one. Apply the phase $(-1)^{\operatorname{tr}(\lambda_j xyz)}$ to the three symbols at each $j$. Taking $f$ to be the product of the three encoding functions proves the logical action. Initialize every message symbol in the equal superposition of the field elements zero and one. After correction and decoding this gives $l$ copies of the CCZ gate applied to $|+++\rangle$.

Each symbol phase uses at most $8^3$ binary CCZ gates by trilinearity. Each costs seven injected phase rotations by
\[
 4xyz=x+y+z-(x\oplus y)-(y\oplus z)-(x\oplus z)+(x\oplus y\oplus z)
\]
on bits. Compute and undo the parities with controlled bit flips. Let $\mathsf T$ denote the phase gate with diagonal entries $1$ and $\exp(i\pi/4)$, and let $S=\mathsf T^2$. For an injected $\mathsf T$ rotation, add the data bit to the resource bit, measure the latter in $Z$, and apply $S$ on outcome one. An input $Z$ error therefore leaves a data $Z$ up to phase. An extra $S^\dagger$ gives an inverse rotation. Such errors propagate through this circuit only as phase Paulis within the same symbol position. Each position thus uses at most $7\cdot8^3=3584$ phase wires. We reserve one further wire per position for the conversion below. This accounts for the bundle width $3585$ used throughout the paper.

\emph{Syndrome recovery.}
In each block identify phase errors with a field vector $z$ by the nondegenerate trace pairing. In this convention the phase on a word $w$ is $(-1)^{\operatorname{tr}(\sum_j z_j w_j)}$. The translations from $\mathcal L(K\infty-Q)$ stabilize the ideal output. Translation by the evaluations of $\alpha f$ has measured sign $(-1)^{\operatorname{tr}(\alpha s(f))}$. Taking $\alpha$ through a binary field basis therefore determines all coordinates of
$s(f)=\sum_j z_j f(P_j)$.
For at most $t$ erroneous positions solve for a nonzero locator $A\in \mathcal L((t+g)\infty)$ with
\[
 s(AB)=0\qquad (B\in \mathcal L((K-t-g)\infty-Q)).
\]
Such a function exists since the locator space has dimension at least $t+1$ and one can require vanishing at each error. Conversely the $B$-space interpolates arbitrarily on the support since removing those places leaves degree at least $K-2t-g-l\ge 2g-1$. Testing one support point at a time gives $z_j A(P_j)=0$. Thus every solution vanishes there. The locator has at most $t+g$ zeros among the $P_j$. On this larger set the original translation space also interpolates since the remaining degree is at least $K-l-t-g\ge 2g-1$, so linear equations recover $z$. Correct it before decoding. Outside the promised radius use any fallback if the equations fail. Evaluation matrices can be fixed with the block. To form each product syndrome one can multiply evaluation vectors and express the result in the translation basis.

\emph{Converting to single-qubit outputs.}
Use $\exp(-i\pi X/4)$ to rotate $m=\floor{l/2}$ further noisy copies to eigenstates of $H=(X+Z)/\sqrt2$ with independent negative signs of probability $e$. Measure $H_i H_{i+1}$ for consecutive positions. A controlled version needs two controlled swaps interleaved with two unconditional $H$ gates on the first wire, since
$(H\otimes I)\,\mathrm{Swap}\,(H\otimes I)\,\mathrm{Swap}=H\otimes H$
and the inactive branch applies $H^2$. Prepare a positive $X$ control and read it in $X$. Each controlled swap uses a Toffoli between two controlled bit flips, hence one CCZ up to Cliffords. To inject CCZ, add the data bits to the resource bits and measure the latter. Translating the cubic phase by the outcome changes it by a quadratic or lower phase, corrected by Cliffords. The $l$ resources suffice. Relative signs specify the error string up to complement. Correct its lighter representative by Paulis, undo the rotation and retain the requested outputs.

\emph{Error and size.}
Preprocess only the phase wires to a fixed error $q_*=2^{-100}$ or smaller. This costs a constant per wire at fixed $e$. For $e>q_*$ use the following version of the seven-qubit procedure~\cite{reich}. In the $H$ frame the state is $(I+x(X+Z))/2$ with $x=(1-2e)/\sqrt2$. Project seven independent copies onto the Steane code with $X$ and $Z$ checks indexed by the binary simplex code of length seven, and decode with all-seven logical $X,Z$. The success probability and updated coordinate are
\[
 (1+14x^4)/64,\qquad x'=(7x^3+8x^7)/(1+14x^4).
\]
Indeed the seven nonzero linear words on the nonzero three-bit vectors have weight four and any two distinct ones intersect in two positions. Only the identity and fourteen pure checks survive in the projector mean. Multiplication by logical $X$ leaves seven weight-three terms and eight weight-seven terms without $Y$, with positive signs. Symmetry and reality give the other coordinates. The numerator of $x'-x$ is $x(2x^2-1)(4x^2-1)(x^2-1)$, positive on $(1/2,1/\sqrt2)$. A bounded number of levels suffices for fixed $e$ by continuity and positive progress on the compact interval up to the required accuracy.

Run a sufficiently large constant times $N$ independent full trees (of depth zero if $e\le q_*$), taking the first required successes and rotating them back to the $T$ frame. Every tree succeeds with probability bounded below by a positive constant. Conditional on the flag pattern its successful outputs are independent. A shortage costs $\exp(-\Omega_e(N))$ by a binomial tail. Given enough successes, the probability of more than $t$ bad positions or at least half negative signs among the $m$ fresh conversion wires is at most
\[
  2^N(3584q_*)^{0.02N}+
  \big(2\sqrt{e(1-e)}\big)^m=\exp(-\Omega_e(N)).
\]
Indeed $t+1>0.02N$ and $3584q_*<2^{-88}$. For the second term each offending sign string has probability at most $(e(1-e))^{m/2}$, and $m/N\ge7/225$. Ties count as failures. Use stabilizer outputs on shortage. Taking the first tower length above a sufficiently large multiple of $r+\ln(1/\eta)$ gives $m\ge r$ and costs only a constant factor in rounding. All encoding registers, supplies and reusable work qubits occupy $O_{e}(N)$ logical qubits.
To supply all required successes, allocate a fixed multiple of $N$ independent trials in advance, large enough in terms of $p$ and the tree count. The probability of too few successes is exponentially small in $N$ by a binomial tail. Increasing the length constant covers this event as well. The trial calendar takes constant time on the path.

\emph{Quantum operations on a path.}
Use a path through the tiles, including local registers, of length $O_e(N)$. A known permutation costs $O_e(N)$ ticks by odd-even transposition. For a binary matrix $M$, compute $y\gets y+Mx$ in linear depth. Reverse the register line by adjacent swaps, adding each source to each destination just before their crossing if the corresponding entry is one. Each pair crosses exactly once and additions from the source bank to the destination bank commute. Restore the order. For invertible $M$ use an empty destination bank and erase the old bank by the same procedure with $M^{-1}$. Preload the gate decisions at the sites executing each crossing, using $O_e(N)$ bits per site. Use dummy registers to keep the schedule fixed. This implements encoding and decoding. The two banks can be interleaved with at most a constant change to the path length. Prepare a bank of positive $X$ controls for the translation generators, apply their binary translation map by the same procedure and measure the controls in $X$. The commuting translations give exactly the required syndromes.

All preprocessing trees have bounded size at fixed $e$. Compact successes by sorting the one-bit flags and swapping the associated qubits in the same steps. Route them to coordinate groups. Each group implements a bounded circuit locally. For a shortfall or an inconsistent solve use a fixed stabilizer fallback, padding the remaining schedule. After decoding, assign the CCZ states to the relative-sign checks, using two colors of consecutive edges. A pass along the path computes the signs from relative parities, counts both possibilities and broadcasts the majority decision. If $\log N$ exceeds the local word size, stream the parity list into the classical array below and count by a serial scan in $O(N\log N)$ cycles. Final routing to representatives also takes $O_e(N)$ ticks. Sorting flags and predetermined permutations never require reading the quantum data.

\emph{Time for classical correction.}
Use a square of $O_e(N^2)$ classical cells at one tile of the path. Here $d=\Omega(N)$, so this fits the assumed layer. The measured syndrome and the correction each have $O(N)$ field entries. Pipeline them over the tile path in $O_e(N)$ ticks, using a predetermined order. Within the square a length-$O(N)$ vector can be loaded or read through one corner by shifting a row in $O(N)$ physical cycles. We allow a constant number of superposed arrays with only local links between layers.

Write $V$ for the matrix with columns the evaluation vectors of a translation basis and precompute $J$ with $JV=I$. Extend the syndrome vector $s$ to a functional $u^\top=s^\top J$ on all coordinates. For matrices $U,B$ of evaluations of locator and test bases, the locator equations have coefficient matrix $B^\top\operatorname{diag}(u)U$. Evaluate the resulting locator, zero the columns of $V^\top$ outside its zero set and solve for the error on the remaining columns, setting all excluded coordinates to zero. Thus a constant number of dense matrix products and linear solves of dimension $O(N)$ suffice.

Each product costs $O(N^2)$ physical cycles. For each inner index broadcast one factor down each column and the other across each row in $O(N)$ cycles, then add their product locally. Rectangular elimination has the same bound. In each column scan for an unused nonzero pivot row, mark it, normalize by a row broadcast, broadcast the normalized row vertically and the elimination factors horizontally, and clear the column in all other rows. All these operations cost $O(N)$ cycles per column. Record each pivot position locally. To solve a homogeneous system set one free variable to one and the rest to zero, then read the pivot entries from the reduced equations. For an inhomogeneous system use the augmented column and zero free variables. Pivot values can be collected one column at a time in the same budget. One can leave pivot rows in place and mask them in later pivot searches, still eliminating later columns in those rows. A final scan detects inconsistent zero rows. A missing required solution triggers fallback. Since $d=\Omega(N)$, this costs $O_e(N)$ logical ticks.

\end{proof}

\section{Two Passes Across a Rectangle}\label{sec:cross}
\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\node[anchor=west,deep] at (-.45,3.05) {\textbf{First pass}\quad independent lines};
\node[anchor=west,deep] at (6,3.05) {\textbf{Second pass}\quad one per line};
\foreach \r in {0,...,4}{
  \pgfmathsetmacro{\yy}{.55*\r}
  \ifnum\r=2 \def\ink{clay}\else\def\ink{teal}\fi
  \draw[draw=\ink!70,fill=\ink!7,rounded corners=2pt] (-.25,\yy-.2) rectangle (4.27,\yy+.2);
  \foreach \c in {0,...,5}{
    \ifnum\r=2
      \fill[\ink] (.8*\c,\yy) ++(-.09,-.09) rectangle ++(.18,.18);
      \fill[\ink] (6.6+.8*\c,\yy) ++(-.09,-.09) rectangle ++(.18,.18);
    \else
      \fill[\ink] (.8*\c,\yy) circle (.075);
      \fill[\ink] (6.6+.8*\c,\yy) circle (.075);
    \fi
  }
}
\foreach \c in {0,...,5}{
  \draw[deep!70,rounded corners=2pt] (6.39+.8*\c,-.22) rectangle (6.81+.8*\c,2.42);
  \draw[->,deep] (6.6+.8*\c,-.23) -- +(0,-.45);
}
\draw[->,deep,thick] (4.62,1.1)--(6.03,1.1);
\node[clay] at (2,-.65) {One marked line};
\node[deep] at (8.6,-1) {At most one affected position each};
\end{tikzpicture}
\caption{Handoff between the two passes. Each symbol denotes a bundle of $3585$ qubits. A marked first line (squares) may corrupt every bundle it produces. The schematic shows incidence only. The actual line lengths are set by the correction radius.}\label{fig:lines}
\end{figure}

As illustrated in Figure~\ref{fig:lines}, the first pass produces many correlated outputs per line. The second pass uses at most one bundle from each such line in any one decoding problem. The proof pays for a failed first pass only once in each second pass, including when every state it returned is wrong.

\paragraph{Routing and the trial cap.}
On a square of side $w$ with bounded slots per tile, any fixed permutation takes $O(w)$ ticks. Pad to equal occupancy. Form a regular bipartite multigraph from source rows to destination rows with one edge per wire. Successive perfect matchings exist by Hall's condition. Assign each matching a distinct intermediate column and lane. Route within rows to these lanes, down columns to destination rows and within rows to final slots by adjacent odd-even transposition. The same argument works on rectangles of bounded aspect ratio. To impose the trial cap, identify all potential trial ticks and subdivide each into $\ceil{W^2/F}=O(A)$ groups of tiles, each of size at most $F$. Delay every dependent operation until all groups have had their slot.

\begin{lemma}[Two-pass amplification]\label{th:stream}
Let $1\le G\le L$. Suppose each tile holds a sufficiently large fixed number of independent bundles of $3585$ dephased wires. All bundles across the grid are independent. Within a bundle signs may be arbitrarily correlated, with probability at most $\exp(-E)$ of any negative sign, where $E-120\ln2\ge c_0G$ for a fixed $c_0>0$. Under ideal processing with $d=\Theta_e(L)$, $O(\sqrt{L/G})$ further ticks and no trials suffice for joint error at most $\epsilon/3$.
\end{lemma}
\begin{proof}
Use the line circuit of Lemma~\ref{th:raw} without preprocessing. For a tower length $N$ of level at least three, give each physical position $3584$ phase wires and one extra wire. At these levels $N/30$ is integral. Use the first $N/30$ extra wires for sign comparisons. Fewer than $N/60$ bad bundles guarantee all phase corrections and a strict majority. This implication holds for each fixed sign string.

Let $t=\ceil{\sqrt{L/G}}\le W$. Split each axis into intervals of length $t$, merging a short remainder into the last one. In a rectangle of width $w$ and height $h$ choose tower lengths $U,M$ at least $K t$, rounded up separately with $U/30\ge3585w$ and $M/30\ge h$. Both are $O(t)$. Run $M$ independent first lines of length $U$, each on a physical row, distributing them as evenly as possible. Each produces $w$ bundles for the columns. Each column now runs one length-$M$ line using its assigned bundle from each row computation. Retain $h$ outputs and deliver one to each tile. A fixed number of slots per tile suffices since both length ratios and the number of first lines per physical row are bounded. Adjacent sorting, the linear operations and the classical arrays of Section~\ref{sec:line} take $O(t)$ ticks in parallel, with separate constant banks for coincident lines. Dephase intermediate wires before using them.

Mark a first line if at least $U/60$ of its inputs are bad. Its marking probability is at most $2^U\exp(-UE/60)$. With fewer than $M/60$ marks all columns succeed simultaneously. Thus the probability of any rectangle error is at most
\[
 2^M(2^U\exp(-UE/60))^{M/60}
 \le \exp\{-MU(E-120\ln2)/3600\}.
\]
The last inequality uses $U\ge60$. Even if a marked line corrupts all its bundles, it contributes only one bad position to each column. Independence is used between first lines, never between columns. Choosing $K$ large enough makes this at most $\epsilon/(3W^2)$ since $t^2G\ge L$ and $W^2=O(k)$. A union bound over at most $W^2$ rectangles proves the claim.
\end{proof}

\begin{theorem}[Linear consumption]\label{th:cross}
For the model of Section~\ref{sec:model}, $O_e(k)$ trials suffice for a deadline of $O_e(A+\sqrt L)$ ticks at $d=\Theta_e(L)$. This order is necessary even with only an expected linear bound on successes.
\end{theorem}
\begin{proof}
Prepare each required bundle locally by Lemma~\ref{th:raw} with $\eta=\exp(-100)$. All resources per tile at this step are constants. Serialize its trials, subdivide by the fixed groups and dephase. This costs $O_e(A)$ ticks. Apply Lemma~\ref{th:stream} with $G=1$, then use the first-fault estimate and Theorem~\ref{th:cost}.
\end{proof}

\section{Distilling Across Successive Batches}\label{sub:confidence}
The two passes of Section~\ref{sec:cross} turn a bundle error exponent $G$ into a final delivery time of order $\sqrt{L/G}$. To exploit a budget of order $kx$, we first produce bundles with $G=\Omega_e(x/P(x))$. We derive the error guarantee for one combination, schedule the combinations on the grid and then choose how much of the budget to spend.

\subsection{Combining Quantum Registers and Confidence Values}
A node now returns a quantum register and an integer. The integer tells the next decoder how much weight to place on this register. A doubtful return can be treated as an erasure. The decoder does not measure the returned wires in the magic basis, nor does it dephase them. We use the magic basis only to bound the effect of the circuit on subspaces.

Let $B$ denote a positive integer common to one level and let the classical confidence $c$ lie in $\{0,\dots,B\}$. On a magic basis string define the charge
\[
 Z_B(c)= (B-c)/2+c\,\mathbf 1\{\text{at least one negative sign}\}.
\]
A bundle in a coherent superposition need not have a definite sign string. Use the same symbol for the diagonal operator on the register and its classical label. A node will maintain $\operatorname{Tr}(\rho\exp(Z_B))\le2$ on its joint return state $\rho$. This implies probability at most $2\exp(-B/2)$ of any negative sign in a hypothetical test. A constant-size leaf supplying any fixed number of wires can start with $B=c=100$ by using Lemma~\ref{th:raw} and enough trials for joint error at most $\exp(-100)$, including shortage.

\begin{lemma}[Combining confidences]\label{lem:confidence}
Let $M=2^m$ and let $l$ be a power of two at most $M/32$. Set
\[
  D_0=\floor{(M-1)/3},\qquad \Delta=D_0-l+2 .
\]
For sufficiently large $M$, take $M$ independent returns satisfying the moment bound with $B\ge100$, each with at least
\[
          1+7(m+1)^3\ceil{2M/l}
\]
wires. A stabilizer circuit can return any fixed number from one through $M$ of the output wires with the moment bound at $B'=\Delta B-2M$. Independence within a register is unnecessary. This is a statement about ideal processing.
\end{lemma}

\begin{proof}
\emph{Phase checks.}
Use the field of order $2^{m+1}$, with nested binary subspaces $V_i$ of dimension $i$ obtained from an ordered basis. Use the $M$ points of a nontrivial coset of $V_m$ as physical positions and $V_{\log_2 l}$ as message points. Repeat the construction of Lemma~\ref{th:raw} with ordinary polynomials of degree at most $D_0$. Interpolation on the $l$ points is onto. Since $3D_0<M$, the functional summing evaluations on the message points times a trace-one element is a linear combination of physical evaluations for every triple product. Thus the same three-block phase circuit gives $l$ logical cubic resources after successful recovery.

Use $\ceil{2M/l}$ copies to provide the two cubic resources per edge of a chain of $M$ extra signs. Return $i$ supplies all phase injections for position $i$ in every copy and the $i$th extra sign. As before, a basis input gives phase errors confined to its bad positions. In each code block the measured translation syndrome consists of the moments
\[
       \sum_{i=1}^M z_i \Gamma(P_i) P_i^j,\qquad 0\le j\le D_0-l ,
\]
where $P_i$ is a physical point, $z_i$ its phase label and $\Gamma$ the monic product of linear factors at the message points. Indeed the polynomials vanishing there are the multiples of $\Gamma$. Any $\Delta-1$ columns are independent by Vandermonde interpolation and $\Gamma(P_i)\ne0$. Distinct phase vectors with the same syndrome differ on at least $\Delta$ positions.

\emph{Decoding with erasures.}
For confidences $c_i$ define
\[
 C(S)=\tfrac12\sum_i(B-c_i)+\sum_{i\in S}c_i,\qquad B_*=\Delta B .
\]
For each syndrome seek a vector of support $S$ with $C(S)<B_*/2$. For two supports $S_1,S_2$, each index in their union contributes at least $B$ to $C(S_1)+C(S_2)$. Distinct vectors with the same syndrome thus have combined cost at least $\Delta B$, proving uniqueness. We use generalized minimum distance decoding~\cite{forney}. To find it, erase positions $c_i\le t$ for each distinct mask obtained from integer $0\le t<B$. There are at most $M+1$ masks. With a threshold uniform on all integers $0,\ldots,B-1$, the mean number erased plus twice the mean number of unerased errors is $2C(S)/B$. Hence one mask works whenever the strict test holds.

For an erased set $U$ with $|U|<\Delta$, put $E_U(X)=\prod_{i\in U}(X-P_i)$. From the measured moments form
\[
 y_j=\sum_i z_i\Gamma(P_i)E_U(P_i)P_i^j,\qquad
 0\le j\le\Delta-2-|U|.
\]
Only unerased positions contribute. Put $t_0=\floor{(\Delta-1-|U|)/2}$. Solve for a nonzero polynomial $a(X)=\sum_{\nu=0}^{t_0}a_\nu X^\nu$ satisfying
\[
 \sum_{\nu=0}^{t_0}a_\nu y_{j+\nu}=0,\qquad 0\le j<t_0 .
\]
If at most $t_0$ errors remain, a polynomial vanishing on them exists. Substitution gives a Vandermonde system on their positions with unknowns $z_i\Gamma(P_i)E_U(P_i)a(P_i)$. It has full column rank, so every solution vanishes at the remaining errors. When $t_0=0$ use the constant one. Solve the original system on the union of the erased positions and the roots. Its size is at most $\Delta-1$. Check the syndrome and weighted cost explicitly. Ignore failed solves and masks with too many erasures.

Apply the selected phase corrections, decode and measure the consecutive relative signs. For each of the two complementary candidate sign strings compute $C$ on the union of all selected phase supports and its negative positions. Choose the cheaper candidate and correct accordingly. For a missing phase solution or a minimum cost $C_*\ge B_*/2$ return maximally mixed wires with confidence zero. Otherwise take
\[
           c'=\min\{B', B_*-2C_*\}.
\]
These are integers since twice every cost is integral. Discard unused wires.

\emph{A charge inequality on subspaces.}
On a basis input write $S_0$ for the bad bundles and $C_0=C(S_0)$. The actual phase supports and negative extra signs lie in $S_0$. If $C_0<B_*/2$, every phase is recovered, comparisons are exact, and the true sign candidate has cost at most $C_0$. A fallback therefore implies $C_0\ge B_*/2$. For a selected candidate either all phase vectors and extra signs agree with the truth or
\[
                             C_0+C_*\ge B_* .
\]
Indeed a wrong phase vector differs on at least $\Delta$ positions, irrespective of subsequent comparisons. With correct phase vectors a wrong sign candidate differs everywhere. In the agreement case the output is perfect and $C_*\le C_0$. Before clipping, with nominal scale $B_*$ and confidence $B_*-2C_*$, its charge is $C_*$. In the disagreement case even the maximum charge $B_*-C_*$ is at most $C_0$. For fallback use nominal confidence zero. If the nominal confidence is at most $B'$, both charges decrease by $M$. Otherwise clipping sets the good charge to zero and reduces the bad charge by at least $M$. Thus every output component obeys
\begin{equation}\label{eq:clip}
               Z_{B'}\le\max\{0,C_0-M\}.
\end{equation}

For clarity, this component statement also bounds coherent inputs. On every refined measurement branch the span of input basis vectors with $\max\{0,C_0-M\}\le y$ maps into the span with $Z_{B'}\le y$. For the trace-preserving channel summing all branches, the pulled-back projector onto $Z_{B'}>y$ is a positive contraction annihilating that input span. It is therefore dominated by the input projector onto $\max\{0,\sum_i Z_{B,i}-M\}>y$. Summing tail inequalities with the positive increments of the exponential gives
\[
 \operatorname{Tr}(\rho_{\rm out}\exp(Z_{B'}))
 \le 1+\exp(-M)\prod_i\operatorname{Tr}(\rho_i\exp(Z_{B,i}))
 \le 1+2^M\exp(-M)\le2 .
\]
Only the last factorization uses independent invocations. It does not condition on the measured confidences.
\end{proof}

\subsection{Scheduling Overlapping Calls}
\begin{lemma}[Overlapping successive calls]\label{lem:pipe}
On a square of side $s=2^n$ with $s^3\le L$, one can return successive independent registers of $3585$ wires in ideal processing. The first return and each subsequent interval take $O_e(s)$ ticks before imposing the global cap. Per return the schedule charges $O_e(s^3)$ trials, with a constant number of quantum registers per tile, and the probability of any negative sign in a hypothetical test is
\[
                \exp\big(-\Omega_e(s^3/P(s))\big)
\]
or less. Use the reliable classical cell layer of Section~\ref{sec:line} with its own nearest-neighbor links operating each physical cycle, including across tile boundaries, still at bounded speed in tiles per tick.
\end{lemma}

\begin{proof}
\emph{Scales.}
Fix a sufficiently large constant $C$ and stop below a sufficiently large constant exponent. At a nonleaf set
\[
 v=\floor{n/3-C\log_2 n},\quad q=2^{2v},\quad u=s/q,\quad
 M=q^3=2^m,\quad l=M/2^{\ceil{\log_2 n}} .
\]
There are $q^2$ child squares of side $u$. Collect $q$ consecutive returns from each child and apply Lemma~\ref{lem:confidence} once to the resulting $M$ registers. The input register width per position is $O(n^4)$. Each child has exponent $n'=n/3+O(\ln n)$ with $n/3\le n'\le n/2$. Choose the cutoff so that every nonleaf child can return the required width, since its own output count grows exponentially in its exponent. Below the cutoff the largest required leaf width is constant. Reset scratch and use fresh trials for every leaf. While collecting new returns, preserve earlier quantum registers and their confidence labels. Do not measure them to decide whether to retry.

For a leaf the claimed bounds follow directly by increasing the constants. For a nonleaf with level sizes $M_i$ and depth $h$ we have $\prod_i M_i=\Theta(s^3)$ and $h=\ln n/\ln3+O(1)$. Indeed $M=(s/u)^3$ telescopes to the cube of the side ratio and leaf sides are bounded. Also $\ln n'=\ln n-\ln 3+O(\ln n/n)$. The sum of these errors is bounded uniformly since the exponents at least double along the reversed path. Since $\Delta\ge M/4$ and $M$ is large,
\[
        B'-16\ge\Delta(B-16),\qquad
        \Delta=\tfrac M3(1+O(1/n)).
\]
The relative errors have summable absolute values down the path. The resulting $B$ is at least a constant times $\prod_i M_i/3^h=\Theta(s^3/P(s))$, and at most $100\prod_i M_i$, so confidence labels have $O(n+1)$ bits. The moment bound proves the error estimate.

\emph{Reversible evaluation.}
We implement the binary subspace polynomial transform of Lin, Chung and Han~\cite{lin} reversibly to avoid a length-$M$ line. Define $S_i(X)=\prod_{v\in V_i}(X-v)$. Starting with $S_0=X$, for $y\in V_{i+1}\setminus V_i$ the recurrence
\[
                 S_{i+1}=S_i^2+S_i(y)S_i
\]
proves additivity and constancy on cosets of $V_i$. Here constancy refers to $S_i$ on a coset of its own kernel. Use the monic degree-$j$ basis polynomials $\phi_j=\prod_{i:\,j_i=1}S_i$ for binary digits $j_i$. On a coset of $V_i$ split a polynomial of degree below $2^i$ into $g+S_{i-1}h$ with both degrees below $2^{i-1}$. On the two half cosets, apply the invertible map
\[
          (g_j,h_j)\longmapsto(g_j+\lambda_0h_j,g_j+\lambda_1h_j)
\]
to each coefficient pair. The two constants differ since their arguments differ outside $V_{i-1}$. Recurse on the halves. This yields $O(m)$ parallel layers of permutations and invertible binary linear operations on $O(m)$ bits, each implementable by polynomially many local controlled bit flips and swaps.

All $\phi_j$ with $j\ge l$ vanish on the message space. Invert evaluation on that space for the first $l$ coefficients, prepare coefficients $l$ through $D_0$ uniformly and set higher ones to zero. Evaluation on the physical coset implements the encoding. Reverse it for decoding. To measure translation syndromes, coherently evaluate the same map on a control bank supported in coordinates $l,\ldots,D_0$, add into the data, undo evaluation and measure the controls in the $X$ basis. The resulting functional can be converted to the moment basis by a precomputed binary matrix. Once the phase corrections are available, use two colors of consecutive edges for the comparison chain. Checks of one color act on disjoint pairs. Compute all relative signs from the edge outcomes by a parallel doubling scheme, then use the chosen orientation for the final Clifford corrections. These steps also use polynomially many layers in $n$.

\emph{A mesh for each active scale.}
Here and below polynomial factors in $n$ have absolute degrees independent of $C$. We explain how simultaneous calls avoid a stack of quantum registers at any tile. Use coordinates starting at one within the top square. At scale $n$ use horizontal rows and vertical columns whose indices have exactly $\ceil{\log_2 n}$ factors of two. Their spacing $p_n$ is between $2n$ and $4n$. The indices of the selected families differ across scales since the exponent at least halves. Each tile therefore carries at most one horizontal and one vertical family, with separate constant lanes at intersections. Leaves have a separate constant bank. All large squares and child squares are aligned with the spacing since their sides are powers of two divisible by it.

Use the crossings of these lines as a smaller square mesh. One step costs $O(p_n)$ ticks by transfers along the reserved lines. A permutation on the whole mesh costs $O(s)$ by the three sorts in Section~\ref{sec:cross}. For computation each of the $M$ positions occupies a patch with polynomially many crossings, in a submesh with side $\sqrt M\,\operatorname{poly}(n)$ in crossing units. Each layer above takes at most a permutation on this submesh and polynomial time within each patch. This includes the polynomial number of parallel code copies and all binary decompositions of field gates. Thus total quantum time after assembly is $O(\sqrt M\,\operatorname{poly}(n))=O(s)$ since $M\le s^2/n^{6C}$. Choose $C$ to absorb these fixed powers and the ones below. All constants refer to a single choice of $C$.

\emph{Classical decoding.}
Each syndrome, record of confidences and correction vector uses $O(M\operatorname{poly}(n))$ bits in total over all copies. The erasure masks need only thresholds zero and distinct confidence values below $B$. For each mask and code block allocate an array of side $O(M\operatorname{poly}(n))$ classical cells. Its elimination procedure is that of Section~\ref{sec:line}, including checks of all returned solutions. The erasure polynomial can also be formed within this time by multiplying successive linear factors along a coefficient row. Evaluations, moment shifts, changes of basis and weighted sums use polynomially many in $n$ dense products, scans or solves of dimension $O(M)$. Field elements have $O(n)$ bits, so every scalar operation, including inversion of a nonzero element by repeated squaring and multiplication, has polynomial cost in $n$.

Run the $O(M\operatorname{poly}(n))$ arrays in parallel in a square at one crossing. Broadcast inputs and reduce selected vectors along rows and columns of the square of arrays. For example one word per component can be sent on a separate parallel track along each array edge. The edge length accommodates the full vector, and a grid traversal takes $O(M^{3/2}\operatorname{poly}(n))$ cycles. After the phase decisions, collect the observed relative signs and evaluate the two union costs by the same resources. The required cell count and cycle count are respectively
\[
 O(M^3\operatorname{poly}(n))=O(d^2),\qquad
 O(M^2\operatorname{poly}(n))=O(sd),
\]
since $M\le s^2/n^{6C}$ absorbs the polynomial factors, $s^6=O(d^2)$ and $s^4=O(sd)$. To gather or return vectors, use a fixed tree along the selected rows and a selected column, of height $O(s)$ in tiles. At each physical tile edge a subtree has at most $O(M\operatorname{poly}(n))=O(d)$ bits. Stream them in predetermined order at one bit per physical cycle along reserved tracks of length $O(d)$ per tile. A tree level takes $O(d)$ cycles, with a full tile hop charged at least one tick. This consumes $O(s)$ ticks. The tracks belong to the separate cell layer. A single classical word per logical tick as the sole intertile connection would require a different bandwidth argument.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=.72cm,>=Stealth,font=\small]
\foreach \i in {0,...,3}{
 \draw[deep!40,dashed] (3*\i,0)--(3*\i,3.85);
 \node[deep,above] at (3*\i,3.83) {$\i$};
}
\foreach \i in {0,...,11}{
 \draw[teal!80,fill=teal!9] (.75*\i+.03,2.9) rectangle ++(.69,.7);
 \draw[->,teal] (.75*\i+.375,3.4)--+(0,-.36);
}
\foreach \x/\y/\name in {0/1.7/1,3/.5/2,6/1.7/3}{
 \fill[teal!16,rounded corners=2pt] (\x+.04,\y) rectangle ++(2.92,.84);
 \node[teal] at (\x+1.5,\y+.42) {Fill \name};
}
\foreach \x/\y/\name in {3/1.7/1,6/.5/2}{
 \fill[clay!13,rounded corners=2pt] (\x+.04,\y) rectangle ++(2.92,.84);
 \node[clay] at (\x+1.5,\y+.42) {Process \name};
}
\node[anchor=east] at (-.12,3.25) {Child arrivals};
\node[anchor=east] at (-.12,2.12) {Bank one};
\node[anchor=east] at (-.12,.92) {Bank two};
\draw[->,deep] (0,0)--(9.45,0) node[right] {Time};
\end{tikzpicture}
\caption{One parent after the child pipeline starts. Time is measured in periods of $Ks$ ticks. The schematic shows four child intervals per period. In general each of $q^2$ children transfers $q$ returns per period. Separate lanes carry the outgoing answers.}\label{fig:time}
\end{figure}

\emph{Handoff and timing.}
Each child contains $(u/p_n)^2$ parent crossings. These accommodate $q$ returned registers with their labels in a constant number of lanes, since $q/u^2\le n^{-6C}$. Route each return within its child square in $O(u)$ ticks. For example, move the outgoing wires by a child permutation to distinct child rows near one parent column. Use those rows to reach the column, then use the column to reach distinct parent crossings. There are enough rows and crossings since the wire count is polynomial in $n$ and $u$ is exponential. The column transfer uses an adjacent line permutation. A parent permutation within this child places the return in its assigned slots. Constant-size leaves can use dedicated handoff lanes. Provide separate transport and storage lanes for one incoming and one outgoing transfer, with two alternating input banks. Transfers to the computation mesh and to the output leave the concurrently filling bank untouched. Each line family has at most one immediate parent and one immediate child scale, so its multiplicity stays bounded. Static routes and instruction tables are reused, and their local size fits in $O(d^2)$ cells.

Figure~\ref{fig:time} shows the two banks. A child produces one return every $Ku$ ticks and transfers it in the following such interval. In $q$ intervals the next parent bank fills. The previous bank is processed during those $Ks$ ticks on independent lanes. Taking $K$ larger than the uniform constants for one computation and one transfer makes this schedule inductive. Writing $\tau(s)$ for the first return time gives $\tau(s)\le\tau(u)+2Ks$ since the last of the $q$ transfers finishes by $\tau(u)+qKu$. Summing over geometrically decreasing sides gives $\tau(s)=O(s)$. Each return consumes $\prod_i M_i$ leaf calls, each with a fixed trial cap, hence $O_e(s^3)$ trials. Stop the leaves after the prescribed calls so every internal node consumes exactly the required batches. Distinct returns occupy separate registers and descend from disjoint leaf calls. In ideal processing their states, including classical labels, remain independent through all these fixed transfers.
\end{proof}

\subsection{Choosing the Input Budget}
\begin{theorem}[Deadline with retained quantum registers]\label{th:retained}
Keep the hypotheses of Theorem~\ref{th:cross}, using the classical links specified in Lemma~\ref{lem:pipe}. Write $A=k/F$ and $P(x)=1+\ln x$. For any $1\le x\le L$, a schedule using $O_e(kx)$ trials on every execution, $O_e(k)$ logical quantum registers and $O_e(kL^2)$ physical qubits attains
\begin{equation}\label{eq:streamUB}
       T=O_e\left(Ax+\sqrt{L P(x)/x}\right)
\end{equation}
logical ticks and $O_e(LT)$ physical cycles at unconditional joint fidelity at least $1-\epsilon$.
\end{theorem}
\begin{proof}
Take the largest power of two $s$ with $s^3\le x$. Then $s\le W$ and $s^3>x/8$. Partition the grid into rectangles of sides in $[s,2s)$ as in Lemma~\ref{th:stream}. On one $s$-square per rectangle run the schedule of Lemma~\ref{lem:pipe} for a sufficiently large constant times $s^2$ returns, moving each into its own slot on a separate bank in $O(s)$ ticks before the next arrives. This supplies a fixed number of independent registers per tile in $O_e(x)$ ticks with $O_e(kx)$ trials. Subdividing trial ticks by the fixed groups of Section~\ref{sec:cross} adds $O_e(Ax)$ ticks. All active circuitry waits together during each subdivision. Storage during these waits is charged.

At this point dephase the returned wires and ignore the confidences. Each bundle has probability at most $\exp(-c_e x/P(x))$ of any negative sign. Its exponent exceeds $120\ln2+1$ by the direct $\exp(-100)$ leaf guarantee. At a nonleaf $B'\ge23M$, so the moment estimate also gives this margin. Apply the two passes of Lemma~\ref{th:stream} on new rectangles with side parameter $\ceil{\sqrt{LP(x)/x}}$. This is at most $W$ since $P(x)\le x$. The first line takes independent bundles, and different first lines remain independent. The second line charges a whole faulty first line once per column. The same rectangle bound with $E-120\ln2=\Omega_e(x/P(x))$ pays for all rectangles with sufficiently large fixed line constants. The first-fault coupling gives the required fidelity since $x\le L\le k$ and $d$ is a sufficiently large multiple of $L$.
\end{proof}

\begin{corollary}[All polynomial exponents]\label{cor:powers}
For $D\ge1$ put $B=\max\{1,(L/A^2)^{1/3}\}$ and $R=\min\{D,B\}$. With $O_e(kD)$ trials the ratio of the achieved deadline to the lower scale in~\eqref{eq:streamLB} is $O_e(P(R)^{1/2})$. In particular, for $A=L^{f+o(1)}$ and $D=L^{g+o(1)}$ with fixed $f,g\ge0$, the optimal logical deadline exponent is
\[
      \max\{f,(1+f)/3,(1-g)/2\}.
\]
\end{corollary}
\begin{proof}
Take $x=R$. Then $Ax\le\max\{A,(AL)^{1/3}\}$ and $\sqrt{L/x}$ is at most the lower scale since for $x=B>1$ it equals $(AL)^{1/3}$ and for $x=B=1$ it is at most $A$. Substitute into~\eqref{eq:streamUB}. A literal cap $Dk$ for $D$ above a fixed constant is met by replacing $x$ by $\max\{1,R/C\}$ with $C$ at least the uniform trial factor. This changes the bound by at most a constant.
\end{proof}

For $F=k$ and $D\ge(LP(L))^{1/3}$, taking $x=(LP(L))^{1/3}$ gives $T=O_e((LP(L))^{1/3})$. At the smaller budget $D=L^{1/3}$, the guarantee is $O_e(L^{1/3}\sqrt{P(L)})$. These are different operating points.

\section{A Single Output Suffices}\label{sub:onebox}
The issue can be isolated from the need to supply many states at once. In particular, a construction at one specific sequence of accuracies and budgets would settle the entire tradeoff.

\begin{theorem}[Reduction to one local output]\label{th:onebox}
Fix the source parameters of Theorem~\ref{th:retained} and its local classical resources. The following existence statements are equivalent, with uniform constants. Grid guarantees include the allowed case of zero processing faults before the terminal channel.
\begin{enumerate}
\item For all admissible $k,F,\epsilon$ and $D\ge1$, one can attain unconditional joint fidelity $1-\epsilon$ or better with $O_e(kD)$ trials per execution, $d=\Theta_e(L)$ and
\[
       T=O_e\left(\max\{A,(AL)^{1/3},\sqrt{L/D}\}\right).
\]
\item The guarantee in (1) holds with ideal processing before the terminal channel for all sufficiently large integers $s$ at
\[
 k=s^3,\qquad F=k,\qquad \epsilon=k\exp(-s^3),\qquad D=s.
\]
\item For every sufficiently large integer $s$, a square of side $O_e(s)$ can deliver one qubit at a prescribed tile with unconditional infidelity at most $\exp(-\Omega_e(s^3))$ to $|T\rangle$ in $O_e(s)$ ticks. Use ideal processing, the fixed per-tile quantum storage, gate and transfer limits of Section~\ref{sec:model}, the same raw trials at most once per tile per tick, product stabilizer initialization and the classical resources at $d=\Theta_e(s^3)$ with $O(\log s)$-bit neighbor words. There is no further global cap or terminal channel.
\end{enumerate}
\end{theorem}
\begin{proof}
The first statement implies the second since $L=k=s^3$ and the three terms have maximum $s$.

For the second implication take any marked qubit. Its marginal infidelity is at most $\epsilon$ since its success projector dominates the joint projector. Before the independent final flip this infidelity is at most $\epsilon/(1-q_d)\le2\epsilon$, by retaining just the no-flip contribution to failure on that qubit. Fix shared seeds with infidelity at most $4\epsilon$. Restrict the protocol to the full backward cone of the mark. Each arriving system, record and decision has its predecessors in the cone. Outgoing systems may be discarded. The cap cannot transmit information from outside by the local control assumption. The original product initialization restricts to the same product on the cone. The cone fits a square of side $O_e(s)$ since $T=O_e(s)$. This restriction gives one qubit with error at most $4s^3\exp(-s^3)$. This proves the third statement.

Conversely set $x=\min\{D,\max\{1,(L/A^2)^{1/3}\}\}$. Bounded $x$ is covered by Theorem~\ref{th:cross} since $\sqrt L=\sqrt{x}\sqrt{L/x}$. For larger $x$, take $s=\floor{\eta x^{1/3}}$ with a sufficiently small fixed $\eta>0$. Partition the grid into rectangles of sides comparable to $s$ that each fit the local square. This is possible since $x\le L^{1/3}$ and $W^2=\Theta(k)$. The word size fits since $s\le k$. The local classical array fits since $s^3\le L$. For local distance $d_0=\Theta_e(s^3)\le d$, dilate both spatial coordinates of the classical cell layout by $\ceil{d/d_0}$. Relay each neighbor operation along the resulting paths, also across tile boundaries. This uses $O(d^2)$ cells and $O(d_0\ceil{d/d_0})=O(d)$ cycles per simulated tick, preserving bounded speed.

Run independent copies successively within each rectangle, resetting the workspace, with a separate bank for delivered wires. Allow $O_e(s)$ ticks to route each answer to its slot. A constant times $s^2$ calls gives the fixed number of bundles per tile required by Lemma~\ref{th:stream}. Each call has $O_e(s^2)$ tiles and $O_e(s)$ launch ticks. Before throttling the sequence takes $O_e(s^3)$ ticks and $O_e(s^5)$ trials per rectangle. The total trial count is $O_e(kx)$. Even for adaptive calls, give every tile a potential trial slot by partitioning all tiles into $\ceil{W^2/F}$ fixed groups. Serialize the groups in each simulated trial tick while holding all other operations. This costs $O_e(Ax)$ ticks with no extra communication.

Dephase the individual answers. Each bundle of $3585$ independent answers has error at most $3585\exp(-\Omega_e(s^3))$. Above a fixed cutoff its exponent exceeds $120\ln2$ by $\Omega_e(x)$. Now apply the two passes of Lemma~\ref{th:stream} with side parameter $\ceil{\sqrt{L/x}}$. They need no trials. The rectangle estimate gives total ideal error at most $\epsilon/3$, and the first-fault estimate at sufficiently large $d=\Theta_e(L)$ covers the full polynomial schedule including stored outputs and the terminal channel. Finally $Ax+\sqrt{L/x}$ is at most twice the stated scale by Corollary~\ref{cor:powers}.
\end{proof}

\section{Where the Recursive Construction Loses a Logarithm}\label{sec:obstruction}
Could a different confidence rule improve the exponent in Lemma~\ref{lem:pipe}? For the specified circuit we can reverse a prescribed output sign by changing a small set of leaves while preserving the entire record available to the decoder.

\paragraph{Circuit conventions.}
Consider a tree of the polynomial nodes in Lemma~\ref{lem:confidence}. Each child supplies one position, including its extra sign and all its phase wires. At each edge use the two controlled swaps and intervening Hadamards in the order specified below, with the same data and control convention. We use the same physical coefficients in every copy at a node, the seven separate rotations for each nonzero binary monomial, and the chain of consecutive comparisons in a fixed order. Local injection outcomes are forgotten after their prescribed frame updates. A decoder may choose any product of physical $Z$ corrections from syndromes and child labels, and any sign corrections by $Y$ in the $H$ frame from those records and the comparisons. It may assign arbitrary classical confidences. Only child labels, syndromes, comparison readouts and independent coins may inform decisions, including aborts. The wiring, comparison order and nonempty returned subset are fixed before any child label is observed and an abort returns maximally mixed wires. These choices include the schedule above. Unused decoded syndrome registers are discarded. All processing here is ideal.

\begin{lemma}[Invisible sign changes]\label{lem:lift}
Let $J$ denote any $D_0+1$ physical positions whose coefficients $\lambda_j$ are nonzero. Any even subset of the $M$ comparison outputs can be flipped by a product of $Z$ operators on input magic wires confined to $J$, using an even number in each child. More precisely, on each retained classical record the output map intertwines input conjugation by that product with output conjugation by the requested mask, restricted to retained wires. In symbols, if $V$ toggles the inputs, $U$ toggles the retained outputs and $\mathcal N_z$ is the subnormalized map on record $z$, then
\[
 \mathcal N_z(V\rho V^\dagger)=U\mathcal N_z(\rho)U^\dagger
 \qquad\text{for every input $\rho$ and record $z$.}
\]
Here $V$ is independent of $z$. The map sums over local injection measurements after their frame updates.
\end{lemma}
\begin{proof}
\emph{Faulty resources.}
For a diagonal gate with phases $f(x)$ of modulus one, injecting the corresponding uniform phase state with sign label $v$ and observing bit string $m$ multiplies the data by
$2^{-r/2} f(x\oplus m)(-1)^{v\cdot(x\oplus m)}$
on $r$ bits. After correcting the known phase ratio, the gate has an extra $Z^v$ and an outcome-dependent scalar sign. Summing over $m$ eliminates every cross term between distinct $v$ by character orthogonality. Thus we may condition on definite phase labels of the injected resources even when the other registers are coherent. This argument applies to the rotations and to decoded cubic resources. It requires only the diagonal Clifford corrections of Section~\ref{sec:line}.

\emph{Comparisons.}
Use data wires $a,b$ and control $c$. A controlled swap consists in temporal order of a controlled bit flip from $a$ to $b$, a Toffoli with target $a$ and controls $b,c$, and the first gate again. Implement the Toffoli by conjugating the cubic gate with $H_a$. Extra resource phases on $a,b,c$ respectively propagate to $X_aX_b,Z_aZ_b,Z_c$ after the swap. Consequently in sector $c=z$ each faulty swap is, up to a common scalar,
\[
 (-1)^{rz}(P\otimes P)\,\mathrm{Swap}^{z}
\]
for a Pauli $P$ and bit $r$. Flipping both data phases of the last swap therefore appends $Y_aY_b$ up to a scalar. A final $H_a$ changes only its sign.

A comparison applies a swap controlled by $c$, then $H_a$, then a second controlled swap and $H_a$. Conjugating either single data $Y$ through both swaps restores its position. The identical Paulis on the two sides of each swap contribute signs independent of $z$. The two Hadamards contribute $(-1)^z$ since the wire visits $a$ an odd number of times exactly when $z=1$. Thus an incoming mask of odd parity on this edge produces one extra $Z_c$. Cancel it by toggling the last control phase. All comparison readouts then agree, up to irrelevant scalar phases on the conditioned branches.

The adjacent pairs span all even binary masks. In detail, for a mask $v$ take edge $(i,i+1)$ with coefficient $\bigoplus_{j\le i}v_j$. The last endpoint agrees since the total parity is zero. Traverse the comparisons in circuit order. Cancel the control effect of the mask already present and append the pair if selected. This prescription depends only on the desired mask and the order. Sign corrections commute up to phase with the accumulated mask. Rotating back takes $Y$ to $\pm Z$.

\emph{Lifting through the code.}
A desired phase on a message bit is a binary linear functional of the evaluated message symbols. Any $D_0+1$ physical values determine the degree-$D_0$ polynomial. Hence the functional is a sum of binary functionals on positions in $J$. Its physical phase acts identically to the logical phase on every evaluation word, and is trivial on translations vanishing at the message points. It leaves their measured syndromes unchanged. This holds throughout the evaluation support, which is preserved by arbitrary diagonal phase errors, translations and phase corrections. In particular the argument does not require decoding to have succeeded. Indeed after inverse linear decoding any residual binary phase character factors into a character on the logical symbols and one on the discarded coordinates. Apply the lift in all three blocks and all copies using the same $J$.

At an active position every field bit participates in a nonzero binary monomial since the trace pairing is nondegenerate and $\lambda_j\ne0$. Each required physical bit phase can therefore be inserted by toggling a singleton rotation input. To make the number of toggles even at a position, if needed toggle also the three rotations on $x,y,x\oplus y$ of one monomial. Their total data phase is zero. This proves the map identity after discarding unused outputs. On abort the mixed fallback is invariant.
\end{proof}

There are enough active positions. Indeed $\sum_j\lambda_j f(P_j)=\beta\sum_i f(Q_i)$ for every polynomial of degree at most $3D_0$. Any $3D_0+1$ point evaluations are independent. Hence at least $3D_0+2-l\ge M-l-1$ positions are active.

\begin{theorem}[Sharp exponent for the recursive schedule]\label{th:sharp}
Use the scales of Lemma~\ref{lem:pipe} and the circuit conventions above. Assume independent leaf preparations using stabilizer operations and raw trials with a common trial bound $R$, fixed label and joint error at most $\delta_0<b$. The constants may depend on $R$ and $\delta_0$, fixed independently of the square size. Every retained root wire has infidelity $\delta$ satisfying
\[
       \ln(1/\delta)=O_e\big(s^3/P(s)\big).
\]
For the confidence decoder with the stated leaf accuracy $\exp(-100)$ this is tight up to constants.
\end{theorem}
\begin{proof}
For a leaf with $w$ wires and at most $R$ trials, refine all records and discards. On a branch with $r\le R$ successes replace the supplies by $I/2$. The normalized output is a stabilizer code projector divided by its rank, by the Pauli measurement update rule. Full-rank raw inputs give the same support. Any proper code lies in a nonidentity Pauli eigenspace, of target weight at most $a$. Thus full-support branches have actual probability at least $1-\delta_0/b$. On each of them comparing the source eigenvalues to $1/2$ above and below gives normalized output at least $(e/(1-e))^R I/2^w$. The weight of a full-support branch can change under the replacement. The normalized bound divides the lower factor $(2e)^r$ for the unnormalized state by the upper factor $(2(1-e))^r$ for its trace. A refined branch is a single linear map, so full support also implies $w\le R$. For the unconditional leaf state $\tau$ and every phase mask $V$ we have
\[
 \tau\succeq \kappa V\tau V^\dagger,\qquad
 \kappa=(1-\delta_0/b)(e/(1-e))^R 2^{-R}>0 .
\]

Select the desired wire and one other comparison wire at the root, possibly discarded. Lemma~\ref{lem:lift} recursively realizes this pair by changing at most
\[
 R_*=\prod_{i=1}^{h}(D_{0,i}+1)
       =O\left(3^{-h}\prod_i M_i\right)
       =O\left(s^3/P(s)\right)
\]
leaves. If a child returns a subset, extend its requested even mask by zeros. The product correction is bounded since $\sum_i 1/M_i=O(1)$. Tensor the leaf comparisons and apply the full channel. The selected marginal dominates $\kappa^{R_*}$ times its phase flip, whence $\delta\ge\kappa^{R_*}(1-\delta)$. Lemma~\ref{lem:pipe} gives the other direction.
\end{proof}

\begin{corollary}[Unequal subtrees]\label{cor:irregular}
Keep the node conventions and leaf assumptions of Theorem~\ref{th:sharp}, allowing different subtrees at every child. At a node with $v$ descendant leaves suppose
\[
 64\le M\le C v^{2/3},\qquad l/M\le\min\{1/32,K/\ln M\}
\]
for fixed $C,K$. With $V$ leaves in total the single-output exponent is $O_{e,C,K}(V/(1+\ln V))$.
\end{corollary}
\begin{proof}
Let the cost of a node denote a sufficient number of changed leaves for any even mask. Use cost one at a leaf. At a node choose the $D_0+1$ cheapest active children for $J$. If child costs are $a_i$, their selected sum is at most $\theta\sum_i a_i$, where
\[
 \theta=\frac{D_0+1}{M-l-1},\qquad 3\theta\le 1+O_K(1/\ln M),\quad 3\theta\le 3/2 .
\]
This uses averaging over the active children and nonnegativity. Put $f(v)=v/(\ln v+c)$ with $c\ge2$, a concave function on $[1,\infty)$ by differentiation. A uniform choice of $c$ gives
\[
       \theta M f(v/M)\le f(v),
       \qquad\text{equivalently}\qquad
       3\ln M\le(3-3\theta)(\ln v+c).
\]
For $M\le v^{1/3}$ the second bound on $3\theta$ suffices. Otherwise $3\ln M\le2\ln v+3\ln C$ and $(3\theta-1)\ln v$ is bounded above by a constant depending only on $K$. Increase $c$ to cover both constants. Jensen's inequality on the child leaf counts now bounds cost by $c f(v)$ inductively. The leaf comparison proves the result.
\end{proof}

The size condition on $M$ states that the simultaneous positions fit in an area proportional to the two-thirds power of the leaf count at that node. The scheduled squares satisfy it since $v=\Theta(s^3)$ locally and $M\le s^2$. With $V=O(s^3)$ even this nonuniform class cannot attain a cubic exponent. A protocol in which one child contributes to several positions need not admit the lift used here.

\subsection{The Final Two Passes Preserve the Obstruction}
The last stage uses a different code and discards all confidence labels. We now show that for the specified assembly this stage cannot remove the loss either.

\begin{corollary}[Necessary side for the two passes]\label{cor:final}
Use the independent $3585$-wire returns of Theorem~\ref{th:retained} with $s^3\le x<8s^3$ and the confidence decoder under the circuit conventions of Theorem~\ref{th:sharp}. Use separate seven-rotation implementations and the two passes of Lemma~\ref{th:stream} on rectangles with sides in $[t,2t)$ and both line lengths $O(t)$. If the output under ideal processing before terminal noise has joint infidelity at most $\epsilon$, then
\[
             t^2\,x/P(x)=\Omega_e(L).
\]
\end{corollary}
\begin{proof}
All $3585$ retained wires belong to the same invocation, and different bundles use disjoint invocations. After dephasing, each bundle has probability at least $\exp(-C_e x/P(x))$ of being entirely negative. Indeed its all-positive probability is bounded away from zero by Lemma~\ref{lem:pipe}. Apply the proof of Theorem~\ref{th:sharp} with a mask on all retained wires and one discarded wire to obtain even parity. There is a spare comparison wire at each nonleaf root by the cutoff choice. At a leaf use the direct operator comparison for the entire mask. The constants absorb rounding since $s^3/P(s)=\Theta(x/P(x))$.

Force all $O(t^2)$ independent bundles in a rectangle to be entirely negative. In a seven-rotation implementation each variable occurs in exactly four of the seven parities. Flipping every rotation input therefore adds zero net phase. All cubic resources are perfect, all extra signs are negative, and every comparison reports agreement. The syndrome is zero, so the bounded-radius decoder gives zero phase correction. The lighter representative is the empty set. Thus every first-pass output is negative, and the same reasoning applies to every second-pass output. This event occurs with probability at least $q=\exp(-C'_e t^2x/P(x))$.

At least $g\ge k/(4t^2)$ rectangles contain marks. Their events are independent, so $1-\epsilon\le(1-q)^g$ and $gq\le2\epsilon$. Consequently $t^2x/P(x)=\Omega_e(\ln(g/\epsilon))$. Also $\ln(k/g)\le\ln(4t^2)=O(t^2)$ and $x/P(x)\ge1$. Adding the bounds proves the claim.
\end{proof}

Since these passes route and compare along lines of length proportional to $t$, the specified schedule spends order $t$ ticks on the final stage. Corollary~\ref{cor:final} matches its second time term in~\eqref{eq:streamUB}. This argument uses the actual majority rule on the final lines.

\subsection{A Cubic Exponent with Extra Local Parallelism}\label{sub:wider}
To separate the launch constraint from storage and internal bandwidth, consider a relaxed local problem. Keep all assumptions of Theorem~\ref{th:onebox}(3), including ideal processing, one trial per tile per tick and no terminal noise, except for the following capacities. Permit $O_e(H)$ quantum registers, $O_e(H)$ parallel local elementary operations on disjoint registers and the original constant transfer limit per neighboring tile pair per tick. Within a tile the controller can operate independent parallel lanes.

\begin{proposition}[Constant intertile bandwidth]\label{prop:relaxed}
With $1\le H\le s$, a fixed multiple of $H$ local lanes per tile suffices in the relaxed model to deliver one output within $O_e(s)$ ticks with infidelity at most
\[
      \exp\left(-\Omega_e\left(s^3\frac{1+\ln H}{1+\ln s}\right)\right).
\]
In particular $H=\ceil{s^\eta}$ for fixed $0<\eta\le1$ gives a cubic exponent.
\end{proposition}
\begin{proof}
Round $s$ down to a power of two and truncate $H$ at the rounded side. For bounded $H$ use Lemma~\ref{lem:pipe}. Otherwise stop that recursion at the first side $u\le H$, after $j$ upper levels. If $j=0$, $u=s$. If $j>0$, the child exponent is at least one third of its parent's, so $H^{1/3}<u\le H$. Each bottom square must return only $O((1+\ln u)^4)$ wires. We show that in $O_e(u)$ ticks it can supply $u^2$ wires with joint error at most $\exp(-c_e u^3)$.

\emph{Within one tile.}
For each of the fixed number of bundles per tile required by the two passes, use Lemma~\ref{th:raw} with $3585$ outputs and error bound $\exp(-100-u)$. Collect the $O_e(u)$ trials in sequence at that tile. Keep the flags and states in separate registers. Treat the sites of the line as banks within the tile and execute the rest of the circuit in $O_e(u)$ ticks using $O_e(u)$ registers and parallel elementary gates. Its classical array of $O_e(u^2)$ cells fits since $d=\Theta_e(s^3)$. Different bundles use fresh trials and reset workspace. Dephase the returns.

\emph{Across the square.}
Apply the rectangle proof of Lemma~\ref{th:stream} on this one square with $w=h=u$, line lengths $U,M=\Theta(u)$ and $E=100+u$. The failure estimate is at most
\[
 \exp\{-UM(100+u-120\ln2)/3600\}\le\exp(-c_e u^3).
\]
Each tile holds a constant number of bundles for this step. The two passes and final routing use constant quantum traffic per edge per tick. For large $u$ the required wires fit among the $u^2$ outputs. Retain them with scale and confidence $\floor{c_e u^3}$, so the exponential moment is at most two. The cutoff on $H$ ensures this scale is at least $100$.

Repeat the bottom job with period $Ku$ for a sufficiently large constant $K$. Allow the ordinary $O(u)$ handoff of Lemma~\ref{lem:pipe} in that period. No two bottom jobs need run concurrently within a tile. The upper levels have total latency $O_e(s)$ and use their original lanes. Each upper level multiplies the scale minus $16$ by at least $\Delta$. As in Lemma~\ref{lem:pipe}, the summable relative errors give $\prod\Delta=\Omega(3^{-j}(s/u)^3)$ and $3^j=\Theta(\ln s/\ln u)$. The final scale is therefore $\Omega_e(s^3\ln H/\ln s)$. Retain one output.
\end{proof}

The extra storage and parallel gates implement the entire bottom line inside one tile. The constant-capacity question in Theorem~\ref{th:onebox}(3) remains open.

\section{Limits of Small Quantum Interfaces}\label{sec:limits}
The single-output question leaves room for coherent storage on an entire square. We quantify two restrictions on the information carried from earlier trials.
 
\begin{proposition}[One-wire interfaces]\label{prop:wire}
Consider a tree of $h$ levels. At level $j$ each node takes $m_j\ge2$ independent copies of $\rho_{q_{j-1}}$, applies stabilizer operations with any positive-probability acceptance rule and retains one dephased qubit $\rho_{q_j}$. There is no additional magic or shared side information. Take $0<q_0=e\le1/2$ and relabel signs so $q_j\le1/2$. For $V_h=\prod_{j=1}^h m_j$,
\[
 \frac{\ln(1/q_h)}{V_h}
 \le (2/3)^h\big(\ln(1/e)+3\ln(1/b)\big).
\]
Here $V_h$ counts leaves of the successful tree before charging any failed attempts.
\end{proposition}
\begin{proof}
Refine a node to a nonzero branch with a single linear map $K$ from $m$ inputs to one output, measuring discarded systems in a Pauli basis. Applying this map to halves of Bell pairs gives a pure stabilizer vector after normalization. Partition the input halves into two sets $U,V$ of size at most $\ceil{m/2}$ and call the output $o$. Some stabilizer acts nontrivially on $o$ and touches at most one of $U,V$. Otherwise the stabilizer expansion of the projector gives
\[
 \rho_{oU}=I_o/2\otimes\rho_U,\qquad
 \rho_{oV}=I_o/2\otimes\rho_V .
\]
Purity would give both $\operatorname{rank}\rho_V=2\operatorname{rank}\rho_U$ and the reverse equality with $U,V$ exchanged.

Moving the input Pauli through the Bell pairs by transposition gives $KQ=\pm R K$ for some input Pauli $Q$ of weight at most $\ceil{m/2}$ and a nonidentity output Pauli $R$. For $0<q\le1/2$, comparison of the two eigenvalues on each affected input gives
\[
 Q\rho_q^{\otimes m}Q^\dagger\preceq C\rho_q^{\otimes m},\qquad
 C=((1-q)/q)^{\ceil{m/2}}.
\]
Thus the normalized branch output $\sigma$ satisfies $R\sigma R^\dagger\preceq C\sigma$. For either magic sign projector $\pi$, the minimum eigenvalue of $2I-\pi-R^\dagger\pi R$ is at least $1-1/\sqrt2=2b$. Testing against $I-\pi$ yields
\[
 (1+C)\operatorname{Tr}((I-\pi)\sigma)\ge2b .
\]
The bound survives averaging accepted branches and dephasing. Hence $q_j\ge bq_{j-1}^{\ceil{m_j/2}}$. Divide logarithms by $V_j$, use $\ceil{m_j/2}/m_j\le2/3$ and sum the additive terms using $V_j\ge2^j$.
\end{proof}

With unboundedly many such levels, the error exponent per leaf vanishes. A circuit that keeps coherent work registers across nodes can violate the interface assumption. 

\subsection{Retaining Quantum Memory between Batches}\label{sub:retain}
We now allow coherent updates, unrestricted classical records and postselection. The proof again seeks a low-weight Pauli on the inputs that acts nontrivially on the output. We construct it by combining representatives on consecutive intervals. The key step is to reduce their total cost by a fixed fraction whenever the quantum memory is bounded. 

\begin{theorem}[Bounded quantum memory]\label{th:memory}
Fix $0<e<b$. A stabilizer processor reads $n$ independent $\rho_e$ inputs one at a time and returns one qubit. At each boundary between inputs it retains at most $w$ quantum bits, counting all live quantum systems including auxiliary storage and the output before delivery. There is no external quantum store, rereading or uncounted pre-shared entanglement. The classical record is unrestricted. On any positive-probability acceptance event at this count the output infidelity $\delta$ to $|T\rangle$ satisfies, for fixed $w\ge1$,
\[
 \ln(1/\delta)\le O_{e,w}\left(1+n\exp(-c_w\sqrt{\ln(2+n)})\right)
\]
for some $c_w>0$. The same bound holds with the accepted mean count in place of $n$ for adaptive stopping. In particular a linear error exponent requires unbounded memory.
\end{theorem}

\begin{proof}
Fix a complete nonzero record, refining discards and classical mixtures. As in Proposition~\ref{prop:wire}, this gives a pure stabilizer vector on the output and the reference halves of the inputs. Even when the order of calls is adaptive, the reference halves can be numbered in order on this record. Across a cut after any prefix the Schmidt rank is at most $2^w$, since the sum over a basis of the live memory separates the tensors before and after the cut. For any consecutive interval two such boundaries give rank at most $2^{2w}$. Fixed classical data do not carry a quantum index. Pad on the right to $N=2^h<2n$ leaves with uncoupled stabilizer factors for $n\ge1$.

\emph{Pauli labels on an interval.}
Work modulo phases, so Pauli labels form a binary vector space with the nondegenerate alternating commutation form. A Lagrangian is a commuting subspace of half the ambient dimension. For a dyadic interval $I$, let $S_I$ denote the labels of stabilizers supported there and put
\[
        P_I=S_I^\perp/S_I,\qquad b_I=|I|-\dim S_I .
\]
The perpendicular is taken on $I$. Tracing out all other wires in the stabilizer expansion gives a normalized projector of rank $2^{b_I}$, so $b_I\le B=2w$. The quotient has symplectic dimension $2b_I$.

For every Lagrangian $G\subseteq P_I$ consider linear lifts $F:G\to S_I^\perp$ of its labels. Define
\[
     \Phi(I)=\min_{G,F}\sum_{i\in I}\operatorname{rank}F_i ,
\]
where $F_i$ projects the lift onto the two Pauli coordinates of wire $i$. The minimum exists and is at most $2|I|$. Every label in a minimizing lift has weight at most $\Phi(I)$.

\emph{Combining intervals.}
Divide $I$ into $m$ equal dyadic children $I_j$, possibly skipping levels. Write $U=\bigoplus_j P_{I_j}$ and $S=S_I/(\bigoplus_j S_{I_j})$ inside $U$. This embedding is well defined since a stabilizer commutes with every child stabilizer. Taking the perpendicular and quotient in stages identifies $P_I=S^\perp/S$ in $U$. The relation
\[
 \mathcal S=\{([x],x):x\in S^\perp\}\subseteq P_I\oplus U
\]
is Lagrangian since the pairings cancel over the binary field and its dimension is half. Let $D=\bigoplus_j G_j$ for minimizing child Lagrangians with lifts $F_j$, and set $R=\mathcal S\cap(P_I\oplus D)$. Its projection $G$ onto $P_I$ is Lagrangian. Indeed it is isotropic, and if $p\perp G$ then
\[
       (p,0)\in R^\perp=\mathcal S+(0\oplus D),
\]
so $p\in G$. Any linear section of $R\to G$, followed by the child lifts, gives a parent lift. Write $V=\sum_j\Phi(I_j)$. We prove the uniform estimate
\begin{equation}\label{eq:contraction}
 \Phi(I)\le (1-2^{-B-2})V+4|I|/m .
\end{equation}

For each wire choose a basis of the scalar coordinate functionals of its child lift, extended by zero on the other children. There are $V$ such functionals with multiplicities. Under a section the rank at a wire can only decrease, by at least the number of these basis functions killed identically. Let $H$ denote the kernel of $R\to G$, identified with a subspace of $D$. Choose a uniform random linear section by independently adding uniform elements of $H$ on a basis of $G$. A functional nonzero on $H$ vanishes along the section with probability $2^{-b_I}$. A functional zero on all of $R$ always vanishes. If at least half of the functions fall into these two classes, averaging proves~\eqref{eq:contraction}.

In the other case more than half of the functions vanish on $H$ but not on $R$. Each then induces a nonzero functional on $G$ independent of the section. Some common value $\lambda\in G^*$ occurs at least $V/(2\cdot2^B)$ times when $V>0$. Choose one occurrence on child $j$. By nondegeneracy choose $p\in P_I$ pairing with $G$ as $\lambda$ and $y\in P_{I_j}$ pairing with $G_j$ as the chosen child functional. Then $(p,y)\in R^\perp$, so $(p,y+d)\in\mathcal S$ for some $d\in D$. Replace $G$ by the Lagrangian spanned by $\ker\lambda$ in $G$ and $p$. Use the old section on this kernel. On the new generator use $y+d$, with arbitrary lifting on child $j$ and the minimizing lifts elsewhere. Alternatively add to this generator and its representative an old section pair with $\lambda$-value one. Both choices commute with the kernel, and the new generator lies outside $G$ in both cases. On the other children each function in the common class vanishes on the kernel and takes opposite values for the two choices. One choice therefore kills at least half of these occurrences outside $j$. At most $2|I|/m$ occurrences were on $j$ and replacing its lift adds at most $2|I|/m$ to the cost. Thus the saving is at least $2^{-B-2}V-3|I|/m$. This proves~\eqref{eq:contraction}. The case $V=0$ follows from any section.

\emph{From rank to error.}
For $h\ge1$ group the binary levels into $H_0=\floor{h/r}$ groups with $r=\ceil{\sqrt h}$, merging any leftover levels into the first group. Each branching factor is at least $2^r$. With $c=2^{-B-2}$, iteration gives
\[
  \Phi(\mathrm{root})/N\le 2(1-c)^{H_0}+4\cdot2^{-r}/c .
\]
If the output marginal of the stabilizer vector has rank one, it is a fixed stabilizer state and the branch error is at least $b$. Otherwise $b_{\rm root}=1$ by purity. The global stabilizers project onto all of $P_{\rm root}$ after quotienting by $S_{\rm root}$, since the image has dimension two and there is no output-only stabilizer. Thus the nonzero minimizing label pairs with a nonidentity output Pauli. Changing its lift by a root stabilizer preserves this property. Dropping dummy factors and transposing as in Proposition~\ref{prop:wire} yields an input Pauli of weight at most $\Phi(\mathrm{root})$ implementing that output Pauli. Since $KQ=\pm RK$, applying $K$ to the input comparison puts the same branch probability on both sides. Dividing by that probability gives
\[
             \delta\ge\frac{2b}{1+((1-e)/e)^{\Phi(\mathrm{root})}}.
\]
This proves the claim uniformly over records, absorbing $n=0,1$ into the constants. With accepted mean $\bar n>0$, at least half the accepted mass has count at most $2\bar n$. The function $x\exp(-c_w\sqrt{\ln(2+x)})$ is increasing for sufficiently small $c_w>0$, so averaging over this mass proves the mean version. At mean zero use the stabilizer bound.
\end{proof}

For a one-pass processor with fixed count and error exponent $\Omega(n)$, the rank estimate gives $w\ge \tfrac12(\log_2\ln n-\log_2\ln\ln n)-O(1)$. Indeed take $r=B+C$ with $C$ large enough to make $4\cdot2^{-r}/c$ smaller than half the necessary normalized weight. The first term then requires $2^B(B+C)=\Omega(\ln n)$, with the same conclusion if $r>h$.

\subsection{Occasional Cuts of Small Width}
Quantum memory may grow between two batches and shrink briefly at handoff. The interval proof still constrains such a schedule.

\begin{corollary}[Repeated narrow cuts]\label{cor:reset}
In the ideal local problem of Theorem~\ref{th:onebox}(3), suppose that on every refined record a computation of $O(s)$ ticks can be partitioned into consecutive segments of length at most $\ell=o(s)$, with at most $w$ live quantum bits at each internal cut. No memory restriction inside a segment is needed. For fixed $w$, the error exponent is $o(s^3)$. This also holds for
$w\le(1/2-\xi)\log_2\ln(s/\ell)$ for any fixed $0<\xi<1/2$.
\end{corollary}
\begin{proof}
Use $w\ge1$ to count the output. Merge segments greedily up to length $2\ell$. All but the last then have length at least $\ell$. Use the merged segments as leaves of a binary tree, padding with empty leaves to a power of two $N=2^h=\Theta(s/\ell)$ large enough for all records. Each leaf contains at most $m=O(s^2\ell)$ reference wires by the launch constraint. Dyadic intervals still have Schmidt rank at most $2^{2w}$ since their end cuts are retained. The proof of~\eqref{eq:contraction} uses the size of one exceptional child only in the additive term. At a node containing $t$ leaves with $a$ equal groups it thus gives an additive term $4mt/a$ by using the capacity $mt$ in place of actual length. At the bottom use $\Phi\le2m$. Consequently
\[
 \frac{\Phi(\mathrm{root})}{mN}
 \le 2(1-c)^{\floor{h/r}}+4\cdot2^{-r}/c,
 \qquad c=2^{-2w-2}.
\]
Take $r=2w+\ceil{\log_2\ln(h+2)}+3$. Then $2^{-r}/c=o(1)$ and $ch/r\to\infty$ under either hypothesis. Since $mN=O(s^3)$ the record comparison of Theorem~\ref{th:memory} gives the result uniformly, and hence also after averaging.
\end{proof}

\section{One Child Serving Several Positions}\label{sec:sharing}
A child can send different wires of its return to several physical positions. This breaks the correspondence between positions and independent calls used in Section~\ref{sec:obstruction}. We analyze three ways of distributing these wires. The first keeps a physical position intact within each copy. The second allows arbitrary assignments down to individual rotations. The third spreads repeated occurrences of a bit among many suppliers.

\paragraph{Fixed wiring.}
Use the square scales of Lemma~\ref{lem:pipe}. A node with $M=2^m$ independent child calls uses the polynomial circuits, cubic resources and comparison chain of Section~\ref{sec:obstruction}. Each rotation and each extra sign uses a separate input wire. A fixed assignment specifies which child supplies each wire. One child may supply any number of positions in any number of copies, subject to a total of at most $W_m\le C(1+m)^a$ wires per child for fixed $C,a$. Use only the wires needed by the parent. Each return thus has polynomial width in its own $m$ since the parent square exponent is at most three times the child exponent. Fix the cutoff sufficiently large that every nonleaf child supplies strictly fewer wires than its own chain length. This leaves a discarded comparison wire for parity adjustment. Take the root to return one wire or a fixed bundle. Keep the decoder conventions and independent bounded leaves of Theorem~\ref{th:sharp}. In particular labels do not change the wiring. We analyze the circuit regardless of its routing cost. The bounds thus also apply to realizations that fit the original grid.

\begin{theorem}[Multiple positions per child]\label{th:sharing}
Write $\delta$ for the infidelity of any specified root wire. Under fixed wiring,
\[
 \ln(1/\delta)=O\left(\frac{s^3}{P(s)^{\log_3 2}}\right).
\]
If each active position within each polynomial copy takes all its phase wires from one child, the stronger bound $O(s^3/P(s))$ holds. The owner may change across copies, and the extra signs have no such restriction. Constants may depend on the fixed width and leaf parameters.
\end{theorem}

\subsection{Intact Positions}
For a given copy let $A_0$ denote its number of active physical positions. Select each child independently with probability
\[
        p_m=(D_0+1)/(M-l-1)+1/m .
\]
The mean number of selected active positions is $p_m A_0\ge D_0+1+A_0/m$. Each child owns at most $W_m$ positions. Thus the variance is at most $MW_m^2$. Chebyshev's inequality bounds the failure probability by $O(m^2 W_m^2/M)$ per copy. A union bound over the $O(m)$ copies and the analogous count of selected children gives a single choice of at most $(p_m+1/m)M$ children covering at least $D_0+1$ active positions in every copy.

Use the interpolation in Lemma~\ref{lem:lift} with a separate set of positions in each copy. The three-rotation parity adjustment is local to one monomial, so each selected child receives an even request. All other children are untouched. The fraction used is at most $1/3+O(1/m)$, and $\sum_i1/m_i=O(1)$ along a path. The same tensor comparison as in Theorem~\ref{th:sharp} gives the stronger bound. This proves the intact-position part of Theorem~\ref{th:sharing}.

\subsection{Access to Two of the Three Registers}
When individual rotations have different owners, some field bits may be accessible and others inaccessible at the same physical site. We first find one set of suppliers that suffices for two complete registers in every copy. These registers may differ from copy to copy.

\begin{lemma}[Half of the suppliers]\label{lem:half}
At a sufficiently large node, choose in advance polynomially many designated extra signs. There exists a set of exactly $M/2$ children including their suppliers with the following property. In each copy, on two of its three registers, all logical cubic phase bits can be changed arbitrarily by toggling selected rotation inputs, with zero syndrome change and zero logical change elsewhere. These translations are available independently.
\end{lemma}
\begin{proof}
For each active position in one copy regard the three field values as a binary vector. Each separate rotation acts on a binary linear form of this vector, namely one of the seven nonempty parities of a monomial. Mark a register at that position if some vector annihilates all forms from selected children and has a nonzero component in the register. For an unmarked register all its coordinate functionals belong to the span of selected forms by taking the double annihilator. A toggle of a rotation input adds precisely its form as a binary phase.

Consider complementary choices of children. Two distinct registers cannot be marked at the same position for the respective choices. Indeed choose a nonzero witness bit in each of those two registers. Some nonzero monomial contains both bits, since fixing two basis elements in the trace trilinear form gives a nonzero functional on the remaining factor. On this monomial the two restricted witnesses are nonzero binary triples. Some parity evaluates to one on both, whether the triples coincide or are independent. Its owner belongs to one of the two choices, a contradiction.

Pair the children arbitrarily and choose one per pair by independent fair coins. Complementation preserves the law, so the expected mark counts of any two registers sum to at most $A_0$. At least two registers have mean count at most $A_0/2$. Changing one coin changes each count by at most $2W_m$. Its variance is $O(M W_m^2)$, by revealing the coins one at a time and summing the variances of the orthogonal conditional expectation increments. By Chebyshev's inequality, simultaneously in all copies both chosen registers have at most $A_0/2+M/32$ marks with positive probability. Here the union bound costs only $O(m)$ factors.

Exchange selected and unselected children to include all designated suppliers. This changes each count by at most a polynomial in $m$. Each chosen register still has at least $D_0+1$ unmarked active positions since $A_0\ge M-l-1$ and $l\le M/32$. Interpolate separately for each register there. At an unmarked position we can realize its binary phases with zero phase on the other two registers. Adding the toggles modulo two therefore realizes arbitrary simultaneous requests. No parity condition on a selected child's request is needed in this lemma.
\end{proof}

\paragraph{A comparison with randomized phase bits.}
Work in the rotated frame where the target is the positive eigenstate of $H$. Call an $X$ or $Z$ eigenstate a pole in this proof. Each pole has both magic-basis probabilities at least $b$. We will lower-bound states in positive semidefinite order by subnormalized mixtures of products of poles. Keeping the label inside the mixture is essential.

\begin{lemma}[Comparison with a product component]\label{lem:bell}
For each of the two cubic injections in a comparison, suppose that two of the three phase bits are independent fair bits. All specified fair bits are jointly uniform and independent of the remaining labels and inputs. Given a product of two poles, the joint state of the readout and the data dominates a mixture of products of poles, each with its readout, of total weight at least $1/8$. If one input is a pole and the other an arbitrary Pauli eigenstate, the same weight suffices to preserve a pole on the first and a Pauli eigenstate on the other, in either order.
\end{lemma}
\begin{proof}
Condition on the remaining phase bits. If a control phase is fair, averaging it dephases the comparison control in the computational basis since both swaps preserve the control. Retain the sector zero and either $X$ readout, of joint probability $1/4$. For fixed remaining data faults the two Hadamards and interleaved Paulis act by local Paulis in this sector. Averaging the fair data bits can be handled as a mixture. This proves both assertions in this case.

Otherwise both data phases are fair on each swap. The independent averages over $X\otimes X$ and $Z\otimes Z$ dephase in their common Bell eigenbasis after each swap. For the four Bell projectors $\Pi_u$, the averaged channel is
\[
 \frac14\sum_{P\in\{I,X,Y,Z\}}(P\otimes P)\rho(P\otimes P)^\dagger
   =\sum_u\Pi_u\rho\Pi_u .
\]
The identity holds with a spectator system since the four joint eigenvalue pairs are distinct. Write
\[
 A=\Phi^+,\quad B=\Psi^-,\quad C=\Phi^-,\quad D=\Psi^+,
\]
\[
 \Phi^\pm=(|00\rangle\pm|11\rangle)/\sqrt2,\quad
 \Psi^\pm=(|01\rangle\pm|10\rangle)/\sqrt2 .
\]
Only $B$ has negative swap eigenvalue. The controlled swap commutes with the corresponding Bell projectors. The middle $H$ on the first wire takes each of $A,B$ to equal squared amplitudes on $C,D$ and conversely. Thus each path $u\to v$ has weight $p_u/2$ for initial Bell probability $p_u$. Its control readout is the product of the two swap signs up to a common known sign on this conditioned branch.

The groups $\{A,B\}$ and $\{C,D\}$ are the two eigenspaces of $Y\otimes Y$. Each has mass $1/2$ since one input is a pole. Choose $u$ in the first group with $p_u\ge1/4$. If $u=A$, the positive product of signs yields weight at least $1/8$ on each of $C,D$ and at least $1/4$ on $A$ from the other group. The corresponding state dominates $|00\rangle\langle00|/8$ since $|00\rangle$ belongs to the span of $A,C$. If $u=B$, the negative product gives $B,C,D$ and we use $|01\rangle$ in the span of $B,D$. The final $H$ takes poles to poles.
\end{proof}

\paragraph{One protected input.}
Suppose only one input is a pole and the other can be entangled with exterior systems. The protected output can still be kept as a Pauli eigenstate in a product with the exterior, within each component of a mixture of weight at least $1/8$. In the control-dephased case retain sector zero as before. In the Bell case keep paths from $u=A,B$, of total mass $1/2$. Conditional on each $u$, the state on the exterior is the same on the two paths to $C,D$, with the same readout. Their equal mixture is the normalized projector onto the positive $Y\otimes Y$ eigenspace, a mixture of products of $Y$ eigenstates. The final $H$ preserves this class. This proof uses a product between the protected pole and everything else at the entrance to the comparison.

\subsection{Iterating the Product Component}
\begin{proof}[Proof of the arbitrary-assignment part of Theorem~\ref{th:sharing}]
For a return of side $s=2^n$ maintain
\[
 \rho_{\text{label},Q}\succeq
 \exp(-E_n)\sum_\nu p_\nu|\lambda_\nu\rangle\langle\lambda_\nu|
                  \otimes \bigotimes_j \sigma_{\nu,j},
 \qquad \sum_\nu p_\nu=1 ,
\]
where each $\sigma_{\nu,j}$ is a pole projector in the rotated frame. The label may vary with the component. At leaves this holds with bounded $E_n$ by the full-support argument of Theorem~\ref{th:sharp}. All subsequent replacements use positivity of the actual instruments, so the mixture need not be recognized by the device.

\emph{Uniform phase bits.}
Call the retained vertices of the comparison path the core. Designate the extra signs at all core vertices and their immediate neighbors. Apply Lemma~\ref{lem:half} and substitute the induction bound on its $M/2$ children, leaving the other independent states intact. Fix one term of each substituted mixture, including its label. Marginalizing the local injection measurements dephases all rotation inputs in the magic basis as in Lemma~\ref{lem:lift}. Each selected rotation sign now has both probabilities at least $b$, independently within the fixed product term. Replace these probabilities by uniform ones with weight at least $(2b)^{M W_m}$. Unselected phase labels can be jointly correlated with the unselected extra signs. Condition on these phase labels and keep their conditional exterior state.

The uniform selected bits give a uniform distribution on an affine binary space of syndromes and decoded logical phases before correction. Indeed the induced physical phases are linear, and inverse encoding factors every character on the evaluation support into logical and translation characters. At fixed syndrome and input labels the chosen phase correction only translates the logical labels. Lemma~\ref{lem:half} gives the full translation subspace on the two specified registers per copy while fixing all other components. Hence their phase bits remain jointly uniform even after conditioning on the syndrome and all other logical phase bits. They are independent of the extra signs in this term. Decoder coins may be fixed and averaged at the end. These conditionings describe a sum over all cases, with no requirement that a particular syndrome be likely.

\emph{A fixed order of comparisons.}
Keep every core vertex as a pole, and protect each neighbor outside the core until its last comparison with the core. A neighbor with two core neighbors has no exterior edge and stays a pole. A neighbor with one core neighbor may first meet an exterior vertex on its only other edge. At that time it is still a pole. Use the one-protected-input argument to keep it as a Pauli eigenstate. When two still protected neighbors meet on such an edge both are fresh poles and Lemma~\ref{lem:bell} applies directly. At every core edge one input is a core pole and the other is a pole or a protected Pauli eigenstate. Lemma~\ref{lem:bell} therefore preserves the required property, with the pole on the core side. After its last core edge a neighbor needs no further protection. All edges not involving protected systems can be summed with their readouts retained. Independence of the unused fair phase bits is preserved throughout this sweep.

Only $O(|\mathrm{core}|)$ comparisons require a weight reduction, since the path has degree at most two. After the sweep, sign corrections preserve poles and any mixed abort is itself a mixture of pole products. For an earlier abort, append the unused comparisons on that branch, forget their readouts and replace the data by the prescribed mixed output. The appended channel preserves the mass and original label of that branch. Even if classical decisions depend on every readout, the argument retains each label with its own component and sums their weights. It gives, with $n'$ the child exponent,
\[
               E_n\le (M/2) E_{n'}+O(M W_m+|\mathrm{core}|).
\]
Here and below the width polynomial can be enlarged to cover the output size.

\emph{Summing costs.}
Write $h(n)$ for the number of levels down to a leaf. Multiply the recurrence by $2^{h(n)}/s^3$. Since $Mu^3=s^3$ and $u=2^{n'}$, the coefficient on the similarly normalized child cost is one. The increments are $O(2^{h(n)}W_m/u^3)$, summable since $h(n)=O(\ln n)$ and $n'\ge n/3$. Therefore $E_n=O(s^3/2^{h(n)})$. Every pole has infidelity at least $b$, so $\delta\ge b\exp(-E_n)$. Use $2^{h(n)}=\Theta(P(s)^{\log_3 2})$ to finish.
\end{proof}

\subsection{Dispersion and Adaptive Assignment}
There is a regime in which distributing the inputs makes an invisible logical phase particularly inexpensive. We use the literal seven rotations per binary monomial, including the singleton rotation on each participating bit.

\begin{corollary}[Dispersed singleton rotations]\label{cor:spread}
In the setting of Theorem~\ref{th:sharing}, suppose that for every active position in every copy, the singleton rotations on each particular field bit have at least $\gamma m$ distinct suppliers, for fixed $\gamma>0$. Then for some $c>0$,
\[
 \ln(1/\delta)=O\big(s^3\exp[-c(\ln P(s))^2]\big).
\]
\end{corollary}
\begin{proof}
Select children independently with probability $p=6\ln m/(\gamma m)$ at sufficiently large nodes. The probability of missing an individual singleton type is at most $m^{-6}$. The expected number of positions lacking any required type in one copy is $O(Mm^{-5})$ by a union bound over its $3(m+1)$ bits. With probability tending to one every copy has at least $D_0+1$ fully covered active positions, by Markov's inequality and the $O(m)$ copy count. There is consequently a choice of at most $2pM$ suppliers with this property.

Use these singleton rotations to lift arbitrary requested logical corrections on the full positions. Parity adjustment within an owner is unnecessary here. A nonleaf child retains a proper subset of its comparison chain, so extend an odd request by one discarded wire. In a leaf arbitrary requests are already allowed. At bounded intermediate scales below the sampling threshold select all children and use ordinary interpolation. The proof of Theorem~\ref{th:sharp} now uses at most
\[
 O(s^3)\prod_{i:\,m_i\ \mathrm{large}} O\big(\ln m_i/m_i\big)
\]
leaves. Over the first half of the $h$ levels, $\ln m_i\ge \tfrac12\ln n-O(1)$ since $n_i\ge n/3^i$, $m_i=\Theta(n_i)$ and $h=\ln n/\ln3+O(1)$. Each factor there is at most $\exp(-c'\ln n)$ for a fixed $c'>0$ and large $n$. Use the trivial fraction one at the remaining levels.
\end{proof}

This hypothesis is realizable. Fixing one nonzero basis bit leaves a nonsingular bilinear form on the other two registers, so at least $m+1$ binary monomials contain it. Assign the singleton ports cyclically to the $M$ children, listing all occurrences of each type consecutively, and distribute the remaining ports cyclically as well. The load is polynomial in $m$ and each physical wire still has only one destination. The effect relies on the separate singleton rotations. Algebraic cancellation of repeated rotations changes the circuit.

\paragraph{Routing after observing the child labels.}
The direct sign comparison has one advantage over the product-component proof. It may choose a different perturbation for each fixed record.

\begin{corollary}[Adaptive assignment with bounded splitting]\label{cor:adaptive}
In the tree of Theorem~\ref{th:sharing}, permit each parent to assign the already delivered wires after observing child labels and local coins. Keep child calls independent, their widths and returned subsets fixed and the same capacity bounds on every record. If at most $r$ distinct children supply the rotation wires of each active position in each copy, for fixed $r\ge1$, then
\[
          \ln(1/\delta)=O_r\left(s^3/P(s)^{1/r}\right).
\]
In particular the intact-position bound survives this adaptation. The conclusion of Corollary~\ref{cor:spread} also survives adaptive assignment whenever its dispersion hypothesis holds on every record, without a bound on $r$.
\end{corollary}
\begin{proof}
Fix all internal records used in the calculation, including the child labels and routing coins. Keep the local injection measurements marginalized and each leaf as its original unconditional state with fixed label. At sufficiently large nodes select each child independently with probability
\[
        p_m=\big((D_0+1)/(M-l-1)\big)^{1/r}+1/m .
\]
An active position has every rotation available with probability at least $p_m^r$. Its copy has an expected surplus of $\Omega_r(M/m)$ complete positions beyond $D_0+1$. Each selection variable influences at most $W_m$ positions. The variance argument of Lemma~\ref{lem:half} and a union bound therefore give one set of at most $(3^{-1/r}+O_r(1/m))M$ children covering enough complete positions in every copy. Use singleton toggles there, extending odd requests by a discarded comparison wire at the child. At bounded smaller nodes use all children, at a constant total factor. The number of leaves used for a requested pair at the root is at most $R_*=O_r(s^3\,3^{-h/r})$. Under the dispersion hypothesis use the smaller count proved in Corollary~\ref{cor:spread} instead.

Let $\mathcal N_z$ denote the subnormalized map to the specified root wire on this record $z$, with leaf product state $\tau$. Its wiring is fixed on $z$. Each routing decision is a function of data included in $z$, so a perturbation preserving this record also preserves every decision along the branch. The sign identities of Lemma~\ref{lem:lift} hold on the retained records, so for a mask $V_z$ on at most $R_*$ leaves,
\[
 \mathcal N_z(\tau)\succeq \kappa^{R_*}\mathcal N_z(V_z\tau V_z^\dagger)
      =\kappa^{R_*}Z\mathcal N_z(\tau)Z .
\]
No conditional leaf state occurs in this inequality. Sum over $z$ to get the same marginal comparison as in Theorem~\ref{th:sharp}. In the product-component argument an intermediate label can change, which prevents the same reasoning for unbounded adaptive splitting in general.
\end{proof}

\paragraph{A limit of the local span test.}
It is tempting to select one third of the children in Lemma~\ref{lem:half} by improving the concentration estimate. The next example pinpoints a difficulty. A register is unmarked only when all its physical bit phases can be produced locally at that position.

\begin{proposition}[Threshold for the unmarked-position test]\label{prop:marks}
Fix $0<p<1/2$. For all sufficiently large $M$ there is a fixed wiring with polynomial load in $m$ for which every choice of at most $pM$ children leaves fewer than $M/4$ unmarked active positions on each of two designated registers in one copy.
\end{proposition}
\begin{proof}
Take a sufficiently large odd constant $t$ depending on $p$. Independently at each active position of the first copy choose $t$ distinct suppliers uniformly. In each of the first two registers designate a distinct bit for every $(t+1)/2$-subset of these suppliers. This fits for large $m$. Assign each rotation of a nonzero binary monomial to a supplier belonging to every subset designated by a bit appearing in the rotation. There are at most two such subsets and any two intersect. If none occurs, choose any of the $t$ suppliers.

If at most $(t-1)/2$ of the local suppliers are selected, a whole majority subset is missed. On each of the first two registers the coordinate vector of its designated bit annihilates all selected forms. Thus both registers are marked.

For a fixed global choice of at most $pM$ children the local selected count has mean at most $pt$ and variance at most $t/4$ by sampling without replacement. Choose $t$ so that $1/(4t(1/2-p)^2)\le 2^{-12}$. By Chebyshev's inequality the probability of a selected majority is at most $2^{-12}$. Independence across positions bounds the chance of at least $M/4$ selected majorities by $2^M(2^{-12})^{M/4}$. Even after a union bound over all $2^M$ global choices this tends to zero.

A fixed child occurs at $m$ or more sites with probability at most $\binom{M}{m}(t/M)^m\le t^m/m!$. The union bound over $M=2^m$ children tends to zero. Hence a suitable wiring uses $O(m^4)$ rotations per child in this copy. Distribute all remaining ports evenly. This meets the polynomial width condition.
\end{proof}

The example obstructs only the use of $D_0+1$ fully unmarked positions on each of two registers. Logical phases can also be generated by combining partial information from different positions. The example gives no lower bound on the reliability achievable by the wiring.

\section{Discussion}
For a layer waiting at $k$ specified sites, the time cost of a linear input budget is $\Theta_e(k/F+\sqrt{\ln(k/\epsilon)})$. The launch cap and the area within reach of a site give separate constraints. When the launch cap dominates, additional inputs cannot change the order of the deadline. When propagation dominates, spending more inputs can reduce the distance from which each site must draw its final supply.

At higher budgets the lower bound counts a spacetime volume. In $s$ ticks a square of side $s$ can initiate order $s^3$ trials, while only order $s^2$ qubits can coexist. By Theorem~\ref{th:onebox}, the entire tradeoff hinges on whether one output can use this volume with a constant error exponent per trial. Table~\ref{tab:local} separates the answers for the specific architectures analyzed here. Only the first row concerns unrestricted local protocols at the original capacities.

\begin{table}[htbp]
\centering
\caption{Local infidelity $\delta$ in $O_e(s)$ ticks under ideal processing. The entries describe $E=\ln(1/\delta)$ and $P(s)=1+\ln s$. An upper bound on $E$ limits the attainable accuracy.}\label{tab:local}
\small
\begin{tabular}{@{}p{.50\linewidth}p{.30\linewidth}l@{}}
\toprule
Local setting & Error exponent & Result\\
\midrule
Original grid, best protocol & $\Omega(s^3/P(s))$, $O(s^3)$ & \ref{th:cost}, \ref{lem:pipe}\\
Specified recursion with confidence decoding & $\Theta(s^3/P(s))$ & \ref{th:sharp}\\
Polynomial nodes with fixed rotation assignments & $O(s^3/P(s)^{\log_3 2})$ & \ref{th:sharing}\\
Adaptive assignment with at most $r$ suppliers per position, fixed $r$ & $O_r(s^3/P(s)^{1/r})$ & \ref{cor:adaptive}\\
Extra local registers and gates, $H=\ceil{s^\eta}$ for fixed $0<\eta\le1$ & $\Omega_{e,\eta}(s^3)$ & \ref{prop:relaxed}\\
\bottomrule
\end{tabular}
\end{table}

For the first row, retain one wire of Lemma~\ref{lem:pipe} on the largest dyadic square that fits, using the local classical resources at $d=\Theta_e(s^3)$. In the other direction, the single-record argument of Theorem~\ref{th:cost} bounds infidelity from below by $b r^{O(s^3)}$ since there are at most $O(s^3)$ successes. Here $r=ae/(b(1-e))$ as in that proof. The sharp loss for the specified recursion comes from phase changes that leave the decoder's records invariant. Under fixed assignments of individual rotations, the weaker obstruction comes from a product component that survives in the output. Proposition~\ref{prop:marks} identifies a limitation of the local span test used to find that component. It does not determine the optimal exponent for all assignments.

Two assumptions deserve attention when interpreting these results. The upper bounds use reliable local classical arrays, and the schedules have large constants. Comparing finite factories would require explicit layouts, cycle costs and decoder workloads. Independence of the hidden input signs also enters both the product test on disjoint cones and the error bound for parallel row computations.

The unresolved constant-factor question concerns a protocol with constant storage, gates and transfers per tile. A protocol that distributes one quantum return across different parents would need to control correlations between the resulting computations. Such correlations fall outside the independent subtrees used in the recursive converse.

\section*{Author Contribution Statement}
Tianhang Lu and Runtian Ren are joint first authors. Shengcai Liu and Ke Tang are joint corresponding authors.

OpenAI's Codex assisted with the mathematical investigation, including proof development and checks, the organization and drafting of the manuscript, literature comparisons and preparation of the verification code. The manuscript gives analytical proofs independent of the verification scripts.

\section*{Data and Code Availability}
The two verification scripts are included in the source package. The proofs use no experimental data.


\begin{thebibliography}{99}
\raggedright
\bibitem{bk} Sergei Bravyi and Alexei Kitaev.
\href{https://arxiv.org/abs/quant-ph/0403025v2}{Universal Quantum Computation with ideal Clifford gates and noisy ancillas}. arXiv:quant-ph/0403025v2, 2004. \href{https://doi.org/10.1103/PhysRevA.71.022316}{Publisher DOI}.
\bibitem{reich} Ben W. Reichardt.
\href{https://arxiv.org/abs/quant-ph/0411036v1}{Improved magic states distillation for quantum universality}. arXiv:quant-ph/0411036v1, 2004. \href{https://doi.org/10.1007/s11128-005-7654-8}{Publisher DOI}.
\bibitem{haah} Jeongwan Haah, Matthew B. Hastings, D. Poulin and D. Wecker.
\href{https://arxiv.org/abs/1703.07847v3}{Magic State Distillation with Low Space Overhead and Optimal Asymptotic Input Count}. arXiv:1703.07847v3, 2017. \href{https://doi.org/10.22331/q-2017-10-03-31}{Publisher DOI}.
\bibitem{wills} Adam Wills, Min-Hsiu Hsieh and Hayata Yamasaki.
\href{https://arxiv.org/abs/2408.07764v2}{Constant-Overhead Magic State Distillation}. arXiv:2408.07764v2, 2024. \href{https://doi.org/10.1038/s41567-025-03026-0}{Publisher DOI}.
\bibitem{gg} Louis Golowich and Venkatesan Guruswami.
\href{https://arxiv.org/abs/2408.09254v1}{Asymptotically Good Quantum Codes with Transversal Non-Clifford Gates}. arXiv:2408.09254v1, 2024. \href{https://doi.org/10.1145/3717823.3718234}{Publisher DOI}.
\bibitem{gong} Anqi Gong, Christopher A. Pattison, Patrick Rall and Adam Wills.
\href{https://arxiv.org/abs/2608.09727}{Magic State Distillation via Codes over Binary Extension Fields}. arXiv:2608.09727, 2026. \href{https://doi.org/10.48550/arXiv.2608.09727}{Preprint DOI}.
\bibitem{jones} Cody Jones.
\href{https://arxiv.org/abs/1210.3388v2}{Multilevel distillation of magic states for quantum computing}. arXiv:1210.3388v2, 2013. \href{https://doi.org/10.1103/PhysRevA.87.042305}{Publisher DOI}.
\bibitem{og} Joe O'Gorman and Earl T. Campbell.
\href{https://arxiv.org/abs/1605.07197v2}{Quantum computation with realistic magic state factories}. arXiv:1605.07197v2, 2016. \href{https://doi.org/10.1103/PhysRevA.95.032338}{Publisher DOI}.
\bibitem{ding} Yongshan Ding, Adam Holmes, Ali Javadi-Abhari, Diana Franklin, Margaret Martonosi and Frederic T. Chong.
\href{https://arxiv.org/abs/1809.01302}{Magic-State Functional Units: Mapping and Scheduling Multi-Level Distillation Circuits for Fault-Tolerant Quantum Architectures}. arXiv:1809.01302, 2018. \href{https://doi.org/10.1109/MICRO.2018.00072}{Publisher DOI}.
\bibitem{hirano} Yutaka Hirano and Keisuke Fujii.
\href{https://arxiv.org/abs/2504.12091}{Locality-aware Pauli-based computation for local magic state preparation}. arXiv:2504.12091, 2025. \href{https://doi.org/10.1109/QCE65121.2025.00078}{Publisher DOI}.
\bibitem{wang} Junshi Wang and Prakash Murali.
\href{https://arxiv.org/abs/2509.24402v1}{Orchestrating multi-level magic state distillation: a dynamic pipeline architecture}. arXiv:2509.24402v1, 2025. \href{https://doi.org/10.48550/arXiv.2509.24402}{Preprint DOI}.
\bibitem{price} Aditi Awasthi, Sayam Sethi, Sahil Khan, Gokul Subramanian Ravi and Jonathan Mark Baker.
\href{https://arxiv.org/abs/2605.07983v1}{Price and Payoff: Non-Determinism in Fault Tolerant Quantum Computation}. arXiv:2605.07983v1, 2026. \href{https://doi.org/10.48550/arXiv.2605.07983}{Preprint DOI}.
\bibitem{recursive} Jonathan E. Moussa.
\href{https://arxiv.org/abs/2603.05409v1}{Recursive Magic State Distillation on the Surface Code}. arXiv:2603.05409v1, 2026. \href{https://doi.org/10.48550/arXiv.2603.05409}{Preprint DOI}.
\bibitem{np} Quynh T. Nguyen and Christopher A. Pattison.
\href{https://arxiv.org/abs/2411.03632v2}{Quantum fault tolerance with constant-space and logarithmic-time overheads}. arXiv:2411.03632v2, 2025. \href{https://doi.org/10.48550/arXiv.2411.03632}{Preprint DOI}.
\bibitem{forney} G. D. Forney, Jr.
\href{https://doi.org/10.1109/TIT.1966.1053873}{Generalized minimum distance decoding}. \emph{IEEE Transactions on Information Theory} 12, 125--131, 1966.
\bibitem{bombin} Héctor Bombín, Mihir Pant, Sam Roberts and Karthik I. Seetharam.
\href{https://arxiv.org/abs/2212.00813v1}{Fault-tolerant Post-Selection for Low Overhead Magic State Preparation}. arXiv:2212.00813v1, 2022. \href{https://doi.org/10.1103/PRXQuantum.5.010302}{Publisher DOI}.
\bibitem{nullity} Michael Beverland, Earl Campbell, Mark Howard and Vadym Kliuchnikov.
\href{https://arxiv.org/abs/1904.01124}{Lower bounds on the non-Clifford resources for quantum computations}. arXiv:1904.01124, 2019. \href{https://doi.org/10.1088/2058-9565/ab8963}{Publisher DOI}.
\bibitem{fang} Kun Fang and Zi-Wen Liu.
\href{https://arxiv.org/abs/1909.02540v4}{No-Go Theorems for Quantum Resource Purification}. arXiv:1909.02540v4, 2020. \href{https://doi.org/10.1103/PhysRevLett.125.060405}{Publisher DOI}.
\bibitem{reg} Bartosz Regula.
\href{https://arxiv.org/abs/2109.04481v3}{Probabilistic transformations of quantum resources}. arXiv:2109.04481v3, 2022. \href{https://doi.org/10.1103/PhysRevLett.128.110505}{Publisher DOI}.
\bibitem{order} Llorenç Balada Gaggioli and Jakub Mareček.
\href{https://arxiv.org/abs/2610.31115v1}{The limits of magic-state distillation}. arXiv:2610.31115v1, 2026. \href{https://doi.org/10.48550/arXiv.2610.31115}{Preprint DOI}.
\bibitem{cubic} Jianshuo Gao, Xiao Yuan and Yuan Yao.
\href{https://arxiv.org/abs/2612.10263v1}{Tight Bounds for Magic T-State Preparation}. arXiv:2612.10263v1, 2026. \href{https://doi.org/10.48550/arXiv.2612.10263}{Preprint DOI}.
\bibitem{seq} C. Sch\"on, E. Solano, F. Verstraete, J. I. Cirac and M. M. Wolf.
\href{https://arxiv.org/abs/quant-ph/0501096v1}{Sequential generation of entangled multi-qubit states}. arXiv:quant-ph/0501096v1, 2005. \href{https://doi.org/10.1103/PhysRevLett.95.110503}{Publisher DOI}.
\bibitem{trellis} Harold Ollivier and Jean-Pierre Tillich.
\href{https://arxiv.org/abs/quant-ph/0512041v1}{Trellises for stabilizer codes: definition and uses}. arXiv:quant-ph/0512041v1, 2005. \href{https://doi.org/10.1103/PhysRevA.74.032304}{Publisher DOI}.
\bibitem{sep} Nouédyn Baspin and Anirudh Krishna.
\href{https://arxiv.org/abs/2106.00765v4}{Connectivity constrains quantum codes}. arXiv:2106.00765v4, 2022. \href{https://doi.org/10.22331/q-2022-05-13-711}{Publisher DOI}.
\bibitem{grz} Zeyu Guo and Noga Ron-Zewi.
\href{https://zeyuguo.bitbucket.io/papers/BTT.pdf}{Efficient List-Decoding with Constant Alphabet and List Sizes}. Section~5, pp.~25--27. \href{https://doi.org/10.1109/TIT.2021.3131992}{Publisher DOI}.
\bibitem{lin} Sian-Jheng Lin, Wei-Ho Chung and Yunghsiang S. Han.
\href{https://arxiv.org/abs/1404.3458}{Novel Polynomial Basis and Its Application to Reed-Solomon Erasure Codes}. arXiv:1404.3458, 2014. \href{https://doi.org/10.1109/FOCS.2014.41}{Publisher DOI}.
\end{thebibliography}
\end{document}